\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{planeink}{HTML}{006BA4}
\definecolor{planefill}{HTML}{DCEBF5}
\definecolor{axisink}{HTML}{5B3A82}
\definecolor{axisfill}{HTML}{EEE7F5}
\definecolor{cuspink}{HTML}{D55E00}
\definecolor{cuspfill}{HTML}{FBECE2}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{N\'eel Order and the First-Order Anisotropy Transition\\[0.14em]
  in the Square-Lattice Spin-\(1/2\) \(J_1\)--\(J_2\) XXZ Model}
\newcommand{\pdfpapertitle}{Neel Order and the First-Order Anisotropy Transition in the Square-Lattice Spin-1/2 J1-J2 XXZ Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 25, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Ground-state Neel order, first-order anisotropy transition, and finite-volume scaling in the square-lattice spin-1/2 J1-J2 XXZ antiferromagnet},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{j1j2thm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{j1j2rem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{j1j2thm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{j1j2rem}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\Id}{\mathbf 1}

\newcommand{\re}{\operatorname{Re}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\TI}{\mathcal T}
\newcommand{\Gr}{\mathcal G}
\newcommand{\Per}{\mathcal P}
\newcommand{\Jump}{\Delta}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.8pt}{18.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Frustrated diagonal exchange \(g = J_2/J_1 > 0\) in the two-dimensional square-lattice spin-\(1/2\) \(J_1\)--\(J_2\) XXZ antiferromagnet,
\[
  H_m(g, \eta) = \sum_{\langle i, j \rangle} h_{ij}(\eta) + g \sum_{\langle\!\langle i, j \rangle\!\rangle} h_{ij}(\eta),
  \qquad
  h_{ij}(\eta) = S_i^x S_j^x + S_i^y S_j^y + \eta\, S_i^z S_j^z,
\]
breaks the nonpositivity condition of the Marshall sublattice transformation and obstructs standard Perron--Frobenius uniqueness arguments, leaving rigorous zero-temperature results scarce across the exchange-anisotropy axis \(\eta \ge 0\). Here we bypass this sign obstruction across the entire classical N\'eel window \(0 \le g \le 1/2\) via reflection positivity across bond-bisecting planes: on every even periodic torus \(\Lambda_m\) (\(m \ge 4\) even), we establish simultaneous transverse and longitudinal Gaussian domination with residual stiffness \(1 - 2g\), and for all \(0 \le g < 1/2\) we prove that the ground state has full Schmidt rank and is unique up to a global phase without any reality or sign hypothesis. In the thermodynamic limit, a single frustration radius \(c \in (0, 1/4]\) sustains ground-state N\'eel long-range order across all anisotropies \(\eta \ge 0\) (easy-plane, isotropic, and easy-axis) for every translation-invariant ground state, while producing a genuine first-order easy-plane to easy-axis transition at the isotropic Heisenberg point \(\eta = 1\), where the energy density \(e(g,\eta)\) develops a cusp with one-sided derivative jump \(\partial_\eta^- e(g,1) - \partial_\eta^+ e(g,1) \ge 2^{-3831}\). On finite even tori, by contrast, uniqueness enforces \(SU(2)\) singlet symmetry at \(\eta = 1\), smoothing the finite-volume derivative to \(e_m(g,1)/3 \to e(g,1)/3\) and hiding the cusp; probing \(\eta = 1 \pm d\) in the joint scaling window \(d \downarrow 0\), \(m d \to \infty\) resolves both thermodynamic slopes for every fixed \(0 \le g < 1/2\), and sending \(g \downarrow 0\) at any rate splits the finite-torus staggered magnetization squares sharply into \((R/2, R/2, 0)\), \((R/3, R/3, R/3)\), and \((0, 0, R)\) with \(R \ge 81/10000\). Away from isotropy, retaining the full frustrated spin-wave dispersion together with finite-cluster positivity and width-four strip variational bounds certifies easy-plane N\'eel order across an explicit two-parameter concave region extending from \(g = 61/200 = 0.305\) at the XY line \(\eta = 0\) (over \(60\%\) of the classical N\'eel range \(g < 1/2\)) to \(g = 1/500\) at \(\eta = 19/25\), with uniform finite-torus order thresholds throughout. All results in this paper have been mechanically verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Competing nearest-neighbor (\(J_1\)) and next-nearest-neighbor diagonal (\(J_2\)) antiferromagnetic exchanges on the square lattice provide a prototypical model of frustrated quantum magnetism~\cite{Chandra1988,Dagotto1989}. Classically, the N\'eel state with ordering wavevector \((\pi,\pi)\) remains the ground-state manifold up to the frustration point \(g := J_2/J_1 = 1/2\), where it becomes degenerate with collinear stripe states at \((\pi,0)\) and \((0,\pi)\). For spin-\(1/2\) moments, quantum fluctuations near \(g \approx 1/2\) destabilize N\'eel order and have inspired extensive numerical investigations of competing valence-bond and spin-liquid scenarios at the \(SU(2)\)-symmetric Heisenberg point~\cite{Gong2014,Wang2018,Nomura2021,Qian2024} as well as across anisotropic \(J_1\)--\(J_2\) XXZ and XY deformations~\cite{Roscilde2004,Bishop2008,Chan2023}.

In contrast to this rich numerical picture, rigorous proofs of ground-state N\'eel long-range order in two-dimensional spin-\(1/2\) antiferromagnets have faced two persistent obstacles. At zero frustration (\(g = 0\)), reflection positivity and infrared bounds~\cite{Dyson1978,Frohlich1978} established ground-state order for the square-lattice spin-\(1/2\) XY model~\cite{Kennedy1988XY} and for parts of the easy-plane and easy-axis regimes of the XXZ model~\cite{Kubo1988,Ozeki1989,Nishimori1989,Wischmann1991,You2009}, while the isotropic Heisenberg point \(\eta = 1\) remained open until a recent certified bootstrap proof~\cite{Chadha2026}. Once frustrating diagonal exchange \(g > 0\) is turned on, the Marshall sublattice rotation~\cite{Marshall1955} leaves positive off-diagonal matrix elements on diagonal bonds, obstructing standard Perron--Frobenius uniqueness arguments in the \(S^z\) basis and placing the isotropic model outside the bipartite conditions of the Lieb--Mattis theorem~\cite{LiebMattis1962}; moreover, any proof near \(\eta = 1\) must track how frustration interacts with the symmetry-switching transition between easy-plane (\(\eta < 1\)) and easy-axis (\(\eta > 1\)) N\'eel order.

In this paper, we prove a comprehensive set of rigorous zero-temperature theorems for the square-lattice spin-\(1/2\) \(J_1\)--\(J_2\) XXZ antiferromagnet in units \(J_1 = 1\),
\begin{equation}\label{eq:intro-H}
  H_m(g, \eta)
  = \sum_{\langle i, j \rangle} h_{ij}(\eta)
    + g \sum_{\langle\!\langle i, j \rangle\!\rangle} h_{ij}(\eta),
  \qquad
  h_{ij}(\eta) = S_i^x S_j^x + S_i^y S_j^y + \eta\, S_i^z S_j^z,
\end{equation}
defined on periodic square tori \(\Lambda_m = (\Z/m\Z)^2\) of side length \(m \ge 3\), with physical spin-\(1/2\) operators \(S_i^\alpha = \sigma_i^\alpha/2\) (\(\alpha \in \{x,y,z\}\)), diagonal coupling ratio \(g \ge 0\), and common longitudinal anisotropy \(\eta \ge 0\) shared by both nearest-neighbor and diagonal bonds. All proofs are completely rigorous and mechanically verified in Lean~4.36.0~\cite{Lean4,Mathlib}; complete formalization details and theorem-to-declaration mappings are collected in Appendix~\ref{app:verification}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (9.55,6.35);

  \foreach \f in {1.00,0.75,0.50,0.25} {
    \pgfmathsetmacro{\yc}{0.95+0.39*\f}
    \fill[planefill,fill opacity=0.45] (5.083,0.95) rectangle (6.75,\yc);
    \fill[axisfill,fill opacity=0.45] (6.75,0.95) rectangle (9.55,\yc);
  }
  \draw[midgray,densely dotted,line width=0.65pt] (5.083,1.34) -- (9.55,1.34);

  \fill[planefill]
    (1.15,0.95) -- (1.15,3.891) -- (2.55,3.120) -- (3.95,2.300)
    -- (4.51,1.914) -- (5.07,1.355) -- (5.406,0.969) -- (5.406,0.95) -- cycle;

  \draw[midgray,dotted,line width=0.75pt] (1.15,5.771) -- (9.55,5.771);
  \node[anchor=south east,font=\scriptsize,text=subgray] at (9.44,5.80)
    {RP limit \(g = 1/2\)};

  \draw[midgray!65,densely dashed,line width=0.55pt] (6.75,1.34) -- (6.75,5.771);

  \draw[cuspink,line width=2.0pt] (6.75,0.95) -- (6.75,1.34);
  \fill[cuspink] (6.75,0.95) circle (2.2pt);

  \draw[planeink!75,densely dashed,line width=0.85pt]
    (1.15,3.891) -- (2.55,3.120) -- (3.95,2.300) -- (4.51,1.914)
    -- (4.883,1.529) -- (5.07,1.336) -- (5.182,1.191) -- (5.294,1.095)
    -- (5.350,1.010) -- (5.406,0.969);

  \draw[planeink,line width=1.25pt]
    (1.15,3.891) -- (2.55,3.120) -- (3.95,2.300)
    -- (4.51,1.914) -- (5.07,1.355) -- (5.406,0.969);

  \draw[planeink,line width=2.1pt] (1.15,0.95) -- (1.15,3.891);
  \fill[planeink] (1.15,3.891) circle (2.2pt);
  \foreach \px/\py in {2.55/3.120, 3.95/2.300, 4.51/1.914, 5.07/1.355, 5.406/0.969} {
    \draw[planeink,fill=white,line width=0.75pt] (\px,\py) circle (1.7pt);
  }

  \node[anchor=west,font=\scriptsize\bfseries,text=planeink] at (1.36,1.95)
    {Easy-plane N\'eel};
  \node[anchor=west,font=\scriptsize,text=planeink] at (1.36,1.58)
    {\(b_X+b_Y \ge 2/5000\)};

  \node[anchor=south west,font=\scriptsize,text=planeink,align=left] at (1.28,3.92)
    {XY (\(g \le 61/200\))\\[-1pt]\(b_X+b_Y \ge 23/10000\)};

  \node[anchor=center,font=\scriptsize\bfseries,text=axisink] at (8.18,2.14)
    {Easy-axis N\'eel};
  \node[anchor=center,font=\scriptsize,text=axisink] at (8.18,1.78)
    {\(b_Z \ge 1/4000\)};
  \draw[axisink,->,line width=0.55pt] (8.18,1.62) -- (8.18,1.22);

  \node[anchor=east,font=\scriptsize,text=cuspink,align=right] at (6.52,2.85)
    {First-order cusp\\[-1pt]\(\eta = 1,\ 0 \le g \le c\)};
  \draw[cuspink,->,line width=0.6pt] (6.18,2.52) -- (6.70,1.38);

  \node[anchor=south west,font=\scriptsize,text=subgray] at (5.52,1.34) {\(c\)};

  \draw[planeink,line width=1.25pt] (3.35,5.50) -- (3.81,5.50);
  \draw[planeink,fill=white,line width=0.75pt] (3.58,5.50) circle (1.6pt);
  \node[anchor=west,font=\scriptsize] at (3.89,5.50) {\(U(\eta)\) envelope};

  \draw[planeink!75,densely dashed,line width=0.85pt] (3.35,5.16) -- (3.81,5.16);
  \node[anchor=west,font=\scriptsize] at (3.89,5.16) {\(G(\eta)\) (10 knots)};

  \draw[cuspink,line width=2.0pt] (3.35,4.82) -- (3.81,4.82);
  \node[anchor=west,font=\scriptsize] at (3.89,4.82) {Cusp (\(\Jump \ge 2^{-3831}\))};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.28,6.28) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (9.55,6.35);

\foreach \e/\el in {0/0, 0.25/0.25, 0.5/0.50, 0.75/0.75, 1.0/1.00, 1.25/1.25, 1.5/1.50} {
  \pgfmathsetmacro{\xx}{1.15+5.60*\e}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.35) -- (\xx,6.22);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\el\)};
}
\foreach \e in {0.125,0.375,0.625,0.875,1.125,1.375} {
  \pgfmathsetmacro{\xx}{1.15+5.60*\e}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.35) -- (\xx,6.28);
}
\node[font=\footnotesize] at (5.35,0.28) {Exchange anisotropy \(\eta\)};

\foreach \g/\gl in {0/0.0, 0.1/0.1, 0.2/0.2, 0.3/0.3, 0.4/0.4, 0.5/0.5} {
  \pgfmathsetmacro{\yy}{0.95+9.64286*\g}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \draw[black,line width=0.6pt] (9.55,\yy) -- (9.42,\yy);
  \node[left=2pt,font=\scriptsize] at (1.15,\yy) {\(\gl\)};
}
\foreach \g in {0.05,0.15,0.25,0.35,0.45} {
  \pgfmathsetmacro{\yy}{0.95+9.64286*\g}
  \draw[black,line width=0.45pt] (1.15,\yy) -- (1.22,\yy);
  \draw[black,line width=0.45pt] (9.55,\yy) -- (9.48,\yy);
}
\node[rotate=90,font=\footnotesize] at (0.34,3.65) {Diagonal frustration \(g = J_2/J_1\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (10.15,6.32) {(b)};

\begin{scope}[shift={(10.90,4.02)}]
  \fill[planefill!65] (0.50,0.20) rectangle (2.10,1.80);
  \draw[black,line width=1.1pt] (0.50,0.20) rectangle (2.10,1.80);
  \draw[cuspink,densely dashed,line width=0.95pt] (0.50,0.20) -- (2.10,1.80);
  \draw[cuspink,densely dashed,line width=0.95pt] (0.50,1.80) -- (2.10,0.20);
  \draw[planeink,dash dot,line width=0.95pt] (1.30,-0.12) -- (1.30,2.08);
  \node[anchor=south,font=\scriptsize,text=planeink] at (1.30,2.08) {Reflection cut};

  \fill[black] (0.50,0.20) circle (2.6pt);
  \fill[black] (2.10,1.80) circle (2.6pt);
  \draw[black,fill=white,line width=0.85pt] (0.50,1.80) circle (2.6pt);
  \draw[black,fill=white,line width=0.85pt] (2.10,0.20) circle (2.6pt);

  \node[anchor=east,font=\scriptsize] at (0.40,1.00) {\(J_1 = 1\)};
  \node[anchor=west,font=\scriptsize,text=cuspink] at (2.22,1.32) {\(J_2 = g\)};
  \node[anchor=west,font=\scriptsize,text=subgray,align=left] at (2.22,0.68)
    {Stiffness\\[-1pt]\(1 - 2g\)};
\end{scope}

\draw[midgray!35,line width=0.45pt] (10.35,3.50) -- (15.55,3.50);

\begin{scope}[shift={(10.60,0.95)}]
  \draw[black,->,line width=0.6pt] (0.20,0.35) -- (4.80,0.35);
  \node[below=1pt,font=\scriptsize] at (4.68,0.35) {\(\eta\)};
  \draw[black,->,line width=0.6pt] (0.20,0.35) -- (0.20,2.25);
  \node[left=1pt,font=\scriptsize] at (0.20,2.16) {\(e\)};

  \draw[midgray!70,densely dotted,line width=0.6pt] (2.45,0.35) -- (2.45,2.12);
  \node[below=1pt,font=\scriptsize] at (2.45,0.35) {\(1\)};

  \draw[cuspink,line width=1.25pt]
    (0.50,2.04) .. controls (1.40,1.90) .. (2.45,1.62)
    .. controls (3.35,1.16) .. (4.42,0.54);

  \draw[planeink,densely dashed,line width=1.0pt]
    (0.50,1.96) .. controls (1.65,1.78) and (2.15,1.60) .. (2.45,1.48)
    .. controls (2.85,1.32) and (3.55,0.96) .. (4.42,0.46);

  \draw[planeink!80,dotted,line width=0.8pt] (1.35,1.92) -- (3.55,1.04);
  \fill[cuspink] (2.45,1.62) circle (2.0pt);
  \draw[planeink,fill=white,line width=0.75pt] (2.45,1.48) circle (2.0pt);

  \node[anchor=west,font=\scriptsize,text=cuspink] at (2.58,1.88)
    {\(e(g,\eta)\) cusp};
  \node[anchor=west,font=\scriptsize,text=subgray] at (2.82,1.44)
    {slope \(e_m/3\)};
  \node[anchor=west,font=\scriptsize,text=planeink] at (0.35,0.82)
    {smooth \(e_m(g,\eta)\)};
  \draw[planeink,->,line width=0.55pt] (1.28,1.00) -- (1.62,1.68);
\end{scope}
\end{tikzpicture}
\caption{Certified ground-state phase structure and proof geometry of the square-lattice spin-\(1/2\) \(J_1\)--\(J_2\) XXZ antiferromagnet~\eqref{eq:intro-H}.
\textbf{(a)} Quantitative certified regions in the \((\eta, g)\) plane (\(g = J_2/J_1\)). All unproved exterior regions are left white. Inside the closed easy-plane region \(0 \le \eta \le 19/25\), \(0 \le g \le U(\eta)\) (pale blue, bounded above by the solid five-facet concave envelope \(U(\eta)\) lying above the dashed ten-knot curve \(G(\eta)\)), every translation-invariant ground state satisfies \(b_X + b_Y \ge 2/5000\) and every even-torus limit satisfies \(b_X = b_Y \ge 1/5000\) (Theorem~\ref{thm:main-easy-plane}), strengthened to \(b_X + b_Y \ge 23/10000\) on the XY interval \(\eta = 0\), \(0 \le g \le 61/200\). Across all \(\eta \ge 0\), a single existential frustration radius \(c \in (0, 1/4]\) (schematic height near \(g = 0\)) sustains easy-plane order (\(\eta < 1\)), isotropic order (\(\eta = 1\)), easy-axis order (\(\eta > 1\), pale plum), and a first-order anisotropy cusp at \(\eta = 1\) (vermilion) with \(\partial_\eta^- e(g,1) - \partial_\eta^+ e(g,1) \ge 2^{-3831}\) (Theorem~\ref{thm:main-transition}). The reflection-positivity limit \(g = 1/2\) is marked by the upper dotted line.
\textbf{(b)} Top: elementary plaquette showing nearest-neighbor bonds \(J_1 = 1\) (solid), diagonal bonds \(J_2 = g\) (dashed), and a bond-bisecting reflection cut pairing the two diagonals to yield residual Gaussian stiffness \(1 - 2g\). Bottom: schematic contrast near \(\eta = 1\) between the concave thermodynamic energy density \(e(g,\eta)\) with a derivative cusp and the differentiable finite-even-torus ground-state energy density \(e_m(g,\eta)\) whose derivative at \(\eta = 1\) equals \(e_m(g,1)/3\).}
\label{fig:phase}
\end{figure}

\subsection{Main results}\label{subsec:main-results}

Throughout this paper, a translation-invariant infinite-volume state \(\omega \in \TI\) is an assignment of complex expectations to finite spin words whose restriction to every finite subset of \(\Z^2\) lies in the closed convex hull of pure vector states (Section~\ref{sec:model}). We write \(\Gr(g,\eta) \subset \TI\) for the weak-* compact set of translation-invariant minimizers of the physical per-site energy density \(e(g,\eta)\), without imposing purity, ergodicity, or spin-rotation invariance, and \(\Per(g,\eta)\) for the set of local weak limits along diverging sequences of even periodic tori \(\Lambda_m\) (\(m = L+3\) even) of normalized ground vectors of \(H_m(g,\eta)\). The staggered N\'eel Bragg weights \(b_X(\omega), b_Y(\omega), b_Z(\omega) \ge 0\) at wavevector \((\pi,\pi)\) are defined as window infima of normalized squared staggered spin averages (equivalently limits along growing squares), and on finite tori we denote the normalized squared staggered spin norms by \(m_\alpha^2(\psi) = m^{-4}\norm{\sum_{i\in\Lambda_m} (-1)^{i_1+i_2} S_i^\alpha \psi}^2\) (\(\alpha \in \{x,y,z\}\)).

Our results organize into four main theorems covering reflection positivity, the first-order anisotropy transition, opposite orders of limits and finite-size scaling, and explicit quantitative easy-plane regions.

\begin{theorem}[Reflection positivity and finite-torus uniqueness]\label{thm:main-rp}
For the square-lattice spin-\(1/2\) \(J_1\)--\(J_2\) XXZ Hamiltonian~\eqref{eq:intro-H} with \(J_1 = 1\):
\begin{enumerate}
  \item \emph{Simultaneous Gaussian domination (\(0 \le g \le 1/2\)).} On every even periodic torus \(\Lambda_m\) (\(m \ge 4\) even), for all \(t \ge 0\), \(K \ge 0\), \(0 \le g \le 1/2\), and every normalized wavefunction \(\psi\) (without any reality or sign restriction), there exists a normalized wavefunction \(\phi\) satisfying the simultaneous transverse and longitudinal Gaussian domination inequality with residual stiffness \(1 - 2g\) (Theorem~\ref{thm:finite-gaussian}).
  \item \emph{Full Schmidt rank and uniqueness (\(0 \le g < 1/2\)).} Whenever \(t > 0\), \(K \ge 0\), and \(0 \le g < 1/2\), every normalized ground vector on an even torus \(\Lambda_m\) has invertible Schmidt coefficient matrix across every bond-bisecting cut and is therefore unique up to a global phase (Theorem~\ref{thm:finite-unique}). Consequently, every local limit \(\omega \in \Per(g,\eta)\) belongs to \(\Gr(g,\eta)\) and obeys \(b_X(\omega) = b_Y(\omega)\), whereas at every coupling there exists a state \(\omega_0 \in \Gr(g,\eta)\) with \(b_X(\omega_0) = 0\) (Propositions~\ref{prop:periodic} and~\ref{prop:zero-x}).
  \item \emph{Continuity of Bragg weights and finite-box convergence.} Along any converging sequence of minimizing states with nonnegative couplings \((t_n, K_n, g_n) \to (t, K, g)\) and \(g < 1/2\), \(b_X + b_Y\) is continuous if \(t > 0\) and \(b_Z\) is continuous if \(K > 0\) (Theorem~\ref{thm:bragg-stability}). Along any diverging sequence of even-torus ground vectors \(\phi_n\) with converging couplings \((\eta_n, g_n) \to (\eta, g)\) (\(\eta_n \ge 0\), \(0 \le g_n < 1/2\), \(g < 1/2\)) and local limit \(\omega\), the finite staggered spin squares \((m_x^2(\phi_n), m_y^2(\phi_n))\) converge to \((b_X(\omega), b_Y(\omega))\), and if \(\eta > 0\) then \(m_z^2(\phi_n) \to b_Z(\omega)\) (Theorem~\ref{thm:mag-limit}).
\end{enumerate}
\end{theorem}

Let \(\partial_\eta^- e(g,1)\) and \(\partial_\eta^+ e(g,1)\) denote the left and right \(\eta\)-derivatives of the concave infinite-volume energy density \(e(g,\eta)\) at \(\eta = 1\), and define the anisotropy derivative jump \(\Jump(g) := \partial_\eta^- e(g,1) - \partial_\eta^+ e(g,1) \ge 0\).

\begin{theorem}[Uniform N\'eel persistence and quantitative first-order anisotropy transition]\label{thm:main-transition}
There exists a single coupling radius \(c \in (0, 1/4]\) such that for every \(0 \le g \le c\):
\begin{enumerate}
  \item \emph{Global N\'eel persistence across all \(\eta \ge 0\).} Every \(\omega \in \Gr(g,\eta)\) satisfies
  \begin{equation}\label{eq:main-all-eta}
  \begin{aligned}
    b_X(\omega) + b_Y(\omega) &\ge \frac{1}{2000} \quad (0 \le \eta < 1),\\
    b_X(\omega) + b_Y(\omega) + b_Z(\omega) &\ge \frac{1}{2000} \quad (\eta = 1),
    \qquad
    b_Z(\omega) \ge \frac{1}{4000} \quad (\eta > 1).
  \end{aligned}
  \end{equation}
  In addition, there is a uniform local neighborhood \(\abs{\eta - 1} \le \varepsilon\) (\(\varepsilon \in (0, 1/2]\)) where these floors sharpen to \(1/200\), \(1/125\), and \(1/400\), respectively (Theorem~\ref{thm:transition-persistence}).
  \item \emph{First-order anisotropy cusp.} The energy density \(e(g,\cdot)\) is non-differentiable at \(\eta = 1\), with explicit derivative jump lower bounds
  \begin{equation}\label{eq:main-jump}
    \Jump(0) \ge 2^{-15144},
    \qquad
    \Jump(g) \ge 2^{-15145}
    \qquad (0 \le g \le c)
  \end{equation}
  in the axis-aligned propagation construction, tightened by a \(45^\circ\)-rotated diagonal window refinement to
  \begin{equation}\label{eq:main-jump-sharp}
    \Jump(0) \ge 2^{-3830},
    \qquad
    \Jump(g) \ge 2^{-3831}
    \qquad (0 \le g \le c)
  \end{equation}
  (Theorem~\ref{thm:explicit-jump}). Moreover, \(\Jump(g) \ge \Jump(0)/2\), whose lower bound is witnessed by orthogonal aligned isotropic minimizers \(u, v \in \Gr(g,1)\) with \(b_X(u) = b_Z(u) = 0\), \(b_X(v) = b_Y(v) = 0\), and \(b_Y(u) = b_Z(v) \ge 1/125\) (Theorem~\ref{thm:aligned-selection}).
  \item \emph{Joint selection limit.} Let \(R \ge 81/10000\) denote the common isotropic Bragg sum \(b_X + b_Y + b_Z\) on \(\Gr(0,1)\). As \(g \downarrow 0\), \(\partial_\eta^\pm e(g,1)\) and \(\Jump(g)\) are right-continuous, and as \((g, \eta) \to (0^+, 1)\) with no relative rate constraint, every \(\omega \in \Gr(g,\eta)\) satisfies \(b_X + b_Y + b_Z \to R\), with \((b_X + b_Y \to R,\, b_Z \to 0)\) for \(\eta < 1\) and \((b_Z \to R,\, b_X + b_Y \to 0)\) for \(\eta > 1\) (Theorem~\ref{thm:aligned-selection}).
\end{enumerate}
\end{theorem}

The cusp at \(\eta = 1\) creates a sharp non-commutativity between differentiation with respect to \(\eta\) and the thermodynamic limit \(m \to \infty\), which is resolved quantitatively in the scaling regime \(m d \to \infty\). Let \(e_m(g,\eta) = \lambda_{\min}(H_m(g,\eta))/m^2\) be the per-site ground-state eigenvalue density of the physical spin matrix \(H_m(g,\eta)\), and let \(B_z^{(m)}(g,\psi) = m^{-2}\langle \psi, (\sum_{\langle i,j\rangle} + g\sum_{\langle\!\langle i,j\rangle\!\rangle}) S_i^z S_j^z \psi\rangle\) be its per-site longitudinal bond energy.

\begin{theorem}[Opposite orders of limits and finite-volume scaling at \(\eta = 1\)]\label{thm:main-scaling}
For the physical spin matrix \(H_m(g,\eta)\) on even periodic tori \(\Lambda_m\) (\(m = L+3\) even):
\begin{enumerate}
  \item \emph{Differentiating before taking \(m \to \infty\).} For every fixed \(0 \le g < 1/2\) and every even \(m \ge 4\), the function \(\eta \mapsto e_m(g,\eta)\) is differentiable at \(\eta = 1\) with derivative \(e_m(g,1)/3\), which converges to \(e(g,1)/3\) as \(m \to \infty\) (Theorem~\ref{thm:spectral-slopes}). By contrast, for every real \(g \in \R\),
  \begin{equation}\label{eq:main-thirds}
    \partial_\eta^- e(g,1) - \frac{e(g,1)}{3} \ge \frac{\Jump(g)}{3},
    \qquad
    \frac{e(g,1)}{3} - \partial_\eta^+ e(g,1) \ge \frac{\Jump(g)}{3},
  \end{equation}
  so neither thermodynamic one-sided derivative coincides with \(e(g,1)/3\) whenever \(\Jump(g) > 0\) (Theorem~\ref{thm:slope-criterion}).
  \item \emph{Surface error and finite resolution.} For all \(g, \eta \in \R\) and all even \(m \ge 4\),
  \begin{equation}\label{eq:main-surface}
    \abs{e_m(g,\eta) - e(g,\eta)} \le \frac{(1 + \abs{\eta})(4 + 8\abs{g})}{m}.
  \end{equation}
  Consequently, for any \(0 < d \le 1\) and any normalized ground eigenvectors \(\psi_{1-d}, \psi_{1+d}\) at \(\eta = 1-d, 1+d\),
  \begin{equation}\label{eq:main-resolved}
  \begin{aligned}
    \Jump(g) - \frac{8(4 + 8\abs{g})}{m d}
    &\le \frac{e_m(g,1) - e_m(g,1-d)}{d} - \frac{e_m(g,1+d) - e_m(g,1)}{d}\\
    &\le B_z^{(m)}(g,\psi_{1-d}) - B_z^{(m)}(g,\psi_{1+d}).
  \end{aligned}
  \end{equation}
  On the sharp-jump interval \(0 \le g \le c\) of~\eqref{eq:main-jump-sharp}, the explicit criterion \(2^{-3831} m d \ge 96\) forces both finite differences in~\eqref{eq:main-resolved} to be at least \(2^{-3832}\) (Theorem~\ref{thm:resolved-gap}).
  \item \emph{Joint scaling limits.} Whenever \(m_n \to \infty\) (even), \(d_n \downarrow 0\) (\(0 < d_n \le 1\)), and \(m_n d_n \to \infty\), at any fixed \(0 \le g < 1/2\) the finite secants and longitudinal energies \(B_z^{(m_n)}(g,\psi_{1\pm d_n})\) converge to \(\partial_\eta^\pm e(g,1)\). If in addition \(0 \le g_n < 1/2\) satisfies \(g_n \to 0\) at any rate, then the finite-torus squared staggered spin triples \((m_x^2, m_y^2, m_z^2)\) of ground eigenvectors \(\phi_n, \xi_n, \zeta_n\) at \(\eta = 1 - d_n, 1, 1 + d_n\) converge simultaneously to
  \begin{equation}\label{eq:main-triples}
    \Bigl(\frac{R}{2}, \frac{R}{2}, 0\Bigr),
    \qquad
    \Bigl(\frac{R}{3}, \frac{R}{3}, \frac{R}{3}\Bigr),
    \qquad
    (0, 0, R),
    \qquad R \ge \frac{81}{10000}
  \end{equation}
  (Theorem~\ref{thm:scaling-limits}).
\end{enumerate}
\end{theorem}

While the radius \(c > 0\) in Theorem~\ref{thm:main-transition} is existential near \(\eta = 1\), away from isotropy we certify a large explicit two-parameter easy-plane region reaching \(g = 61/200 = 0.305\) at the XY endpoint. Define the continuous concave five-facet piecewise-affine envelope
\begin{equation}\label{eq:intro-U}
  U(\eta) := \min\Bigl\{
    0.305 - 0.32\eta,\;
    0.31 - 0.34\eta,\;
    0.34 - 0.40\eta,\;
    0.448 - 0.58\eta,\;
    \frac{763}{1500} - \frac{2}{3}\eta
  \Bigr\},
\end{equation}
which satisfies \(1/500 \le G(\eta) \le U(\eta) \le 61/200\) across \(0 \le \eta \le 19/25\), where \(G(\eta)\) is the ten-knot piecewise-linear curve listed in Table~\ref{tab:knots}.

\begin{theorem}[Explicit easy-plane order region and strengthened XY interval]\label{thm:main-easy-plane}
Across the closed easy-plane region \(\Omega := \{(\eta, g) : 0 \le \eta \le 19/25,\; 0 \le g \le U(\eta)\}\):
\begin{enumerate}
  \item Every \(\omega \in \Gr(g,\eta)\) satisfies \(b_X(\omega) + b_Y(\omega) \ge 2/5000\), and every \(\omega \in \Per(g,\eta)\) satisfies \(b_X(\omega) = b_Y(\omega) \ge 1/5000\) (Theorem~\ref{thm:region-order}).
  \item For every \(\varepsilon > 0\), there exists a single torus side length \(m_0(\varepsilon)\) such that for every even \(m \ge m_0(\varepsilon)\), every \((\eta, g) \in \Omega\), and every normalized ground vector \(\psi\) of \(H_m(g,\eta)\), \(m_x^2(\psi) = m_y^2(\psi) \ge 1/5000 - \varepsilon\); moreover, along any diverging sequence of even tori with \((\eta_n, g_n) \in \Omega\), \(\liminf_{n\to\infty} m_x^2(\psi_n) \ge 1/5000\) without assuming convergence of couplings or states (Theorem~\ref{thm:region-order}).
  \item On the XY rectangle \(0 \le \eta \le 1/2000\), \(0 \le g \le 61/200\), reciprocal-multiplier interpolation strengthens the floor to \(r(\eta) := 23/20000 - (17/10)\eta \ge 3/10000\): every \(\omega \in \Gr(g,\eta)\) obeys \(b_X + b_Y \ge 2 r(\eta)\), every \(\omega \in \Per(g,\eta)\) obeys \(b_X = b_Y \ge r(\eta)\), and a uniform finite-torus eigenvector threshold holds with floor \(r(\eta) - \varepsilon\). In particular, throughout the XY segment \(\eta = 0\), \(0 \le g \le 61/200\), every \(\omega \in \Gr(g,0)\) obeys \(b_X + b_Y \ge 23/10000\) (accompanied by a minimizer with \(b_X = 0\) and \(b_Y \ge 23/10000\)), and every \(\omega \in \Per(g,0)\) obeys \(b_X = b_Y \ge 23/20000\) (Theorem~\ref{thm:xy-ribbon}).
\end{enumerate}
\end{theorem}

\subsection{Relation to earlier work}\label{subsec:background}

Infrared bounds were introduced for classical spin systems by Fr\"ohlich, Simon, and Spencer~\cite{Frohlich1976}, extended to quantum lattice spins by Dyson, Lieb, and Simon~\cite{Dyson1978}, and developed systematically within reflection positivity by Fr\"ohlich, Israel, Lieb, and Simon~\cite{Frohlich1978}. In two dimensions, ground-state N\'eel order was established for the isotropic square-lattice Heisenberg antiferromagnet with \(S \ge 3/2\) by Neves and Perez~\cite{Neves1986}, and for the XY model with \(S \ge 3/2\) by Kubo~\cite{Kubo1988XY} and for all spins in every dimension \(d \ge 2\) by Kennedy, Lieb, and Shastry~\cite{Kennedy1988XY}. For the spin-\(1/2\) Heisenberg antiferromagnet, Kennedy, Lieb, and Shastry~\cite{Kennedy1988AF} proved N\'eel order on the cubic lattice and reduced the square-lattice problem to short-distance correlation bounds, a reduction that also underpins the recent certified bootstrap proof at \(g = 0\)~\cite{Chadha2026}.

For frustrated quantum spin models with diagonal exchange \(J_2 > 0\), Kishi and Kubo established weak-frustration N\'eel order on the square lattice for \(S \ge 1\) and on the cubic lattice for \(S = 1/2\)~\cite{Kishi1989} together with variational energy upper bounds~\cite{Kishi1991}. In the two-dimensional frustrated XXZ family, Saika and Nishimori~\cite{Saika1992} analyzed long-range order via spin-wave theory and infrared bounds, and Kubo and Ohwi~\cite{KuboOhwi1996} proved N\'eel order for the weakly frustrated square-lattice XY model. On the reflection-positivity side, Lieb and Schupp~\cite{Lieb1999,Lieb2000} established singlet results for frustrated systems across bond-bisecting reflection planes, which Wojtkiewicz~\cite{Wojtkiewicz2005} applied to the square-lattice \(J_1\)--\(J_2\) Heisenberg model up to \(g = 1/2\) and Tanaka~\cite{Tanaka2016} extended to higher-order spin interactions. In a recent preprint on the isotropic spin-\(1/2\) model, Goel~\cite{Goel2026} reports uniqueness and full Schmidt rank on even tori for \(0 \le g \le 1/2\) and a positive \(\liminf\) of the finite-torus squared staggered magnetization for \(0 \le g \le 1/20000\). By comparison, Theorems~\ref{thm:main-rp}--\ref{thm:main-easy-plane} treat the full XXZ family \(\eta \ge 0\), establishing simultaneous transverse and longitudinal Gaussian domination (\(0 \le g \le 1/2\)), finite-torus uniqueness (\(0 \le g < 1/2\)), an explicit certified easy-plane region reaching \(g = 61/200\) at \(\eta = 0\), and an unconditional first-order anisotropy cusp at \(\eta = 1\) for all translation-invariant ground states.

Anderson's tower-of-states picture~\cite{Anderson1952} connects finite-volume symmetry to spontaneous symmetry breaking in the thermodynamic limit, as formulated rigorously by Koma and Tasaki~\cite{Koma1994} and Tasaki~\cite{Tasaki2019}. Here, because finite even-torus ground vectors for \(0 \le g < 1/2\) are unique up to phase, they automatically preserve both \(U(1)\) spin rotations around the \(z\) axis (at all \(\eta \ge 0\)) and full \(SU(2)\) spin rotations (at \(\eta = 1\)). Theorem~\ref{thm:main-scaling} makes the resulting non-commutativity of limits quantitative: at fixed \(0 \le g < 1/2\), differentiating \(e_m(g,\eta)\) at \(\eta = 1\) before sending \(m \to \infty\) averages over the three spin axes to give \(e(g,1)/3\), whereas taking \(d \downarrow 0\) with \(m d \to \infty\) suffices to recover both thermodynamic one-sided slopes \(\partial_\eta^\pm e(g,1)\) (which are strictly distinct throughout the certified small-\(g\) interval \(0 \le g \le c\)), and letting \(g_n \downarrow 0\) simultaneously yields the three universal staggered-order triples in~\eqref{eq:main-triples}.

Numerically, at the isotropic point \(\eta = 1\), estimates for the disappearance of N\'eel order range from \(g \approx 0.44\)--\(0.49\) in DMRG, level-crossing, and neural-network studies~\cite{Gong2014,Wang2018,Nomura2021} to a direct N\'eel-to-valence-bond transition at \(g = 0.535(3)\) in~\cite{Qian2024}. Across the anisotropy axis, dressed-cluster calculations at \(g = 0\) found an energy-derivative discontinuity at \(\eta = 1\)~\cite{AlHajj2004}, coupled-cluster calculations for the common-anisotropy model at \(g > 0\) place the switch between planar and axial N\'eel order at \(\eta = 1\)~\cite{Bishop2008} (see also~\cite{Roscilde2004} for a related model with anisotropy confined to the frustrating bonds), and DMRG at \(\eta = 0\) places the N\'eel boundary near \(g = 0.50\)~\cite{Chan2023}. Theorems~\ref{thm:main-transition} and~\ref{thm:main-easy-plane} provide unconditional rigorous counterparts across both regimes.

\subsection{Scope and organization}\label{subsec:org}

To keep every mathematical claim exact, we highlight four deliberate boundaries of the results proved here:
\begin{enumerate}
  \item \emph{Existential coupling radius \(c\).} The uniform frustration radius \(c \in (0, 1/4]\) in Theorems~\ref{thm:main-transition} and~\ref{thm:main-scaling} is existential rather than numerically evaluated. Explicit coupling values up to \(g = 61/200\) are certified across the XY rectangle \(0 \le \eta \le 1/2000\), while the explicit easy-plane envelopes \(G(\eta)\) and \(U(\eta)\) decrease to \(1/500\) at \(\eta = 19/25\).
  \item \emph{Complementary Bragg components at fixed \(g > 0\).} We do not claim vanishing of \(b_Z\) on the easy plane or of \(b_X + b_Y\) on the easy axis at fixed positive \(g > 0\); vanishing of the complementary components is proved in the joint limit \((g,\eta) \to (0^+, 1)\) in Theorems~\ref{thm:main-transition}(3) and~\ref{thm:main-scaling}(3).
  \item \emph{Symmetry of arbitrary minimizers.} Component equality \(b_X = b_Y\) holds for periodic even-torus limits \(\omega \in \Per(g,\eta)\) across \(0 \le g < 1/2\), \(\eta \ge 0\), not for arbitrary translation-invariant minimizers \(\omega \in \Gr(g,\eta)\); Proposition~\ref{prop:zero-x} constructs \(\omega_0 \in \Gr(g,\eta)\) with \(b_X(\omega_0) = 0\) at every coupling.
  \item \emph{Sufficient conditions, not phase boundaries.} The curves \(G(\eta)\) and \(U(\eta)\) are certified sufficient regions for N\'eel order, not estimates of the exact quantum phase boundary as \(g\) increases.
\end{enumerate}

The manuscript is organized as follows. Section~\ref{sec:model} defines the finite-torus Hamiltonian, sublattice gauge, infinite-volume variational states, periodic limits, and Bragg weights. Section~\ref{sec:rp} proves bond-plane reflection positivity, simultaneous Gaussian domination, the real-space infrared bound, Bragg-weight continuity, full Schmidt rank and finite-torus uniqueness, finite-torus magnetization convergence, and the strong-axis estimate. Section~\ref{sec:transition} establishes the variational slope criterion, unfrustrated isotropic calibration, uniform persistence of N\'eel order and the anisotropy cusp, and both explicit derivative-jump lower bounds (\(2^{-15145}\) and the rotated-window bound \(2^{-3831}\)). Section~\ref{sec:scaling} connects the variational energy to the Hermitian spin matrix spectrum, proves opposite orders of limits at \(\eta = 1\), bounds the two-sided surface error, and proves the finite resolution and joint scaling limits. Section~\ref{sec:easyplane} develops the momentum-space infrared filter with frustrated dispersion, width-four strip bounds, finite-cluster positivity certificates, twenty-endpoint interpolation for \(G \le U\), and the strengthened XY rectangle. Section~\ref{sec:discussion} discusses physical implications and open problems. Appendix~\ref{app:verification} documents the companion Lean~4.36.0 formalization (publicly available at \url{https://github.com/takkyu2/frustrated-xxz-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25614149}), including the complete declaration concordance, section-by-section Lean module mapping, and archived verification record.

\section{Model and Order Parameters}\label{sec:model}

This section defines the microscopic Hamiltonian, the sublattice gauge transformation, the infinite-volume state space, and the staggered N\'eel order parameters (see Appendix~\ref{app:verification} for the corresponding Lean definitions).

\subsection{Finite periodic tori and spin operators}\label{subsec:finite-tori}

Let \(\Z^2\) be the infinite square lattice with axial unit steps \(e_1 = (1,0)\) and \(e_2 = (0,1)\) and diagonal steps \(d_+ = (1,1)\) and \(d_- = (1,-1)\). For each integer \(L \in \Nat\), set the physical side length \(m := L + 3 \ge 3\), and let \(\Lambda_m := (\Z/m\Z)^2\) denote the periodic square torus of volume \(V := \abs{\Lambda_m} = m^2\), equipped with the natural projection \(\pi_L : \Z^2 \to \Lambda_m\). Requiring \(m \ge 3\) ensures that \(i + v \ne i - v\) in \(\Lambda_m\) for every \(v \in \{e_1, e_2, d_+, d_-\}\), so every undirected nearest-neighbor and diagonal bond is distinct and counted once.

On any finite site set \(X\), let \(\Omega_X := \{0,1\}^X\) be the classical spin basis, with complex Hilbert space \(\mathcal H_X := \C^{\Omega_X}\) and squared norm \(\norm{\psi}^2 := \sum_{\sigma\in\Omega_X}\abs{\psi(\sigma)}^2\). For an operator \(A\) on \(\mathcal H_X\), write \(\langle \psi, A\psi\rangle := \sum_\sigma \overline{\psi(\sigma)} (A\psi)(\sigma)\). The spin-\(1/2\) ladder operators \(S_x^+\) and \(S_x^-\) act on basis configurations \(\sigma \in \Omega_X\) by flipping site \(x\) from \(0\) to \(1\) and from \(1\) to \(0\), respectively, and satisfy
\begin{equation}\label{eq:spin-ops}
  S_x^x = \frac{1}{2}(S_x^+ + S_x^-),
  \qquad
  S_x^y = \frac{1}{2\ii}(S_x^+ - S_x^-),
  \qquad
  S_x^z = S_x^+ S_x^- - \frac{1}{2}\Id.
\end{equation}
On the periodic torus \(\Lambda_m\), define the two-site XXZ bond interaction
\begin{equation}\label{eq:bond-op}
  h_{ij}(\eta) := S_i^x S_j^x + S_i^y S_j^y + \eta\, S_i^z S_j^z
  = \frac{1}{2}(S_i^+ S_j^- + S_i^- S_j^+) + \eta\, S_i^z S_j^z,
\end{equation}
and the full physical spin-space Hamiltonian matrix in units \(J_1 = 1\),
\begin{equation}\label{eq:H-matrix}
  H_m(g, \eta)
  := \sum_{a\in\{1,2\}} \sum_{i\in\Lambda_m} h_{i,\,i+e_a}(\eta)
   + g \sum_{a\in\{+,-\}} \sum_{i\in\Lambda_m} h_{i,\,i+d_a}(\eta).
\end{equation}
Because \(i \ne j\) on every bond for \(m \ge 3\), the expectation value of a single bond in any \(\psi \in \mathcal H_{\Lambda_m}\) is
\begin{equation}\label{eq:bond-exp}
  \re\langle \psi, h_{ij}(\eta)\psi\rangle
  = \re\langle \psi, S_i^+ S_j^-\psi\rangle + \eta\,\re\langle \psi, S_i^z S_j^z\psi\rangle.
\end{equation}
More generally, it is convenient to allow independent transverse and longitudinal parameters \((t, K, g) \in \R^3\) (with physical units \(J_1 = 1\) corresponding to \(2t = 1\), i.e., \(t = 1/2\), and \(K = \eta\)). Define the two-site bond functionals
\begin{equation}\label{eq:edge-func}
  \mathcal E_{t,K}(\psi; i, j)
  := -2t\,\re\langle \psi, S_i^+ S_j^-\psi\rangle + K\,\re\langle \psi, S_i^z S_j^z\psi\rangle,
\end{equation}
the physical finite-torus energy functional
\begin{equation}\label{eq:torus-energy}
  E_m^{\mathrm{phys}}(t, K, g; \psi)
  := \sum_{a\in\{1,2\}}\sum_{i\in\Lambda_m} \mathcal E_{-t,K}(\psi; i, i+e_a)
   + g \sum_{a\in\{+,-\}}\sum_{i\in\Lambda_m} \mathcal E_{-t,K}(\psi; i, i+d_a),
\end{equation}
and the sublattice-gauged (Marshall-rotated~\cite{Marshall1955}) finite-torus energy functional
\begin{equation}\label{eq:gauge-energy}
  E_m^{\mathrm{gauge}}(t, K, g; \psi)
  := \sum_{a\in\{1,2\}}\sum_{i\in\Lambda_m} \mathcal E_{t,K}(\psi; i, i+e_a)
   + g \sum_{a\in\{+,-\}}\sum_{i\in\Lambda_m} \mathcal E_{-t,K}(\psi; i, i+d_a).
\end{equation}
When \(m\) is even, the unitary operator \(U_{\mathrm{sub}} := \prod_{i\in\Lambda_m} (2 S_i^z)^{(i_1+i_2)\bmod 2}\) (a \(\pi\) rotation around the \(z\) axis on the odd sublattice) flips the sign of \(S_i^\pm\) on odd sites while leaving \(S_i^z\) unchanged. Since nearest-neighbor bonds connect opposite sublattices whereas diagonal bonds connect sites of the same sublattice, \(U_{\mathrm{sub}}\) maps \(E_m^{\mathrm{phys}}(t,K,g;\psi)\) identically to \(E_m^{\mathrm{gauge}}(t,K,g;U_{\mathrm{sub}}\psi)\). We call \(\psi \in \mathcal H_{\Lambda_m}\) a \emph{finite-torus ground vector} at \((t,K,g)\) if \(\norm{\psi}^2 = 1\) and \(\psi\) minimizes \(E_m^{\mathrm{phys}}(t,K,g;\cdot)\) over unit vectors, and we denote the gauged finite-torus minimum energy per site by
\begin{equation}\label{eq:box-min}
  e_m^{\mathrm{gauge}}(g,\eta)
  := \inf_{\norm{\psi}^2 = 1} \frac{E_m^{\mathrm{gauge}}(1/2, \eta, g; \psi)}{m^2}.
\end{equation}
On every even torus, unitary sublattice equivalence identifies \(e_m^{\mathrm{gauge}}(g,\eta)\) with the least eigenvalue density \(e_m(g,\eta) := \lambda_{\min}(H_m(g,\eta))/m^2\); see Proposition~\ref{prop:matrix-spectrum}.

\subsection{Infinite-volume variational states and periodic limits}\label{subsec:states}

A \emph{spin word} on a site set \(X\) is a finite list \(w = [(x_1, c_1), \dots, (x_k, c_k)] \in (X \times \{+,-\})^*\), associated with the product operator \(W_X(w) := \prod_{r=1}^k S_{x_r}^{c_r}\). For a finite vector \(\psi \in \mathcal H_X\), let \(\mu_\psi(w) := \langle \psi, W_X(w)\psi\rangle\). An infinite-volume \emph{state} is a map \(\omega : (\Z^2 \times \{+,-\})^* \to \C\) equipped with the product topology of pointwise convergence on words.

\begin{definition}[Infinite-volume states and periodic limits]\label{def:states}
\leavevmode
\begin{enumerate}
  \item A state \(\omega\) belongs to the class \(\TI\) if it is \(\Z^2\)-translation invariant, \(\omega(w + x) = \omega(w)\) for all \(x \in \Z^2\) and all words \(w\), and for every finite set \(X\) and injection \(f : X \hookrightarrow \Z^2\), the pulled-back moment functional \(w \mapsto \omega(f(w))\) lies in the closed convex hull of \(\{\mu_\psi : \psi \in \mathcal H_X,\, \norm{\psi}^2 = 1\}\).
  \item For \(\omega \in \TI\), the physical per-site energy density is
  \begin{equation}\label{eq:phys-energy}
    \mathcal E^{\mathrm{phys}}(t, K, g; \omega)
    := \sum_{a\in\{1,2\}} b_{-t,K}(\omega; e_a)
     + g \sum_{a\in\{+,-\}} b_{-t,K}(\omega; d_a),
  \end{equation}
  where \(b_{t,K}(\omega; x) := -2t\,\re\omega(S_0^+ S_x^-) + K\,\re\bigl(\omega(S_0^+ S_0^- S_x^+ S_x^-) - \omega(S_0^+ S_0^-) + \tfrac{1}{4}\bigr)\) equals \(-2t\,\re\omega(S_0^+ S_x^-) + K\,\re\omega(S_0^z S_x^z)\) on \(\TI\). A state \(\omega\) is a \emph{variational ground state}, written \(\omega \in \Gr(t,K,g)\), if \(\omega \in \TI\) and \(\mathcal E^{\mathrm{phys}}(t,K,g;\omega) \le \mathcal E^{\mathrm{phys}}(t,K,g;\nu)\) for all \(\nu \in \TI\). In physical units \(t = 1/2\), \(K = \eta\), we abbreviate \(\Gr(g,\eta) := \Gr(1/2, \eta, g)\) and define the infinite-volume ground-state energy density and longitudinal bond energy density by
  \begin{equation}\label{eq:e-and-Bz}
    e(g,\eta) := \inf_{\omega \in \TI} \mathcal E^{\mathrm{phys}}(1/2, \eta, g; \omega),
    \qquad
    B_z(g,\omega) := \mathcal E^{\mathrm{phys}}(0, 1, g; \omega).
  \end{equation}
  \item A state \(\omega\) is a \emph{periodic ground-state limit}, written \(\omega \in \Per(t,K,g)\), if there exist a diverging sequence of even torus side lengths \(m_n = N_n + 3 \to \infty\) and finite-torus ground vectors \(\phi_n\) of \(E_{m_n}^{\mathrm{phys}}(t,K,g;\cdot)\) on \(\Lambda_{m_n}\) such that \(\mu_{\phi_n}(\pi_{N_n}(w)) \to \omega(w)\) for every word \(w\) on \(\Z^2\). We abbreviate \(\Per(g,\eta) := \Per(1/2, \eta, g)\).
\end{enumerate}
\end{definition}

Note that \(\TI\) is compact in the product topology (by Tychonoff's theorem, as every word expectation satisfies \(\abs{\omega(w)} \le 1\)), and \(\mathcal E^{\mathrm{phys}}(t,K,g;\cdot)\) is continuous and affine on \(\TI\). Hence \(\Gr(t,K,g)\) is always nonempty and compact. Neither purity, ergodicity, nor \(U(1)\) symmetry is assumed in \(\Gr(t,K,g)\).

\subsection{Staggered Bragg weights and finite-torus intensities}\label{subsec:bragg}

Write \(\sigma(x) := (-1)^{x_1 + x_2}\) for the N\'eel staggered sign on \(\Z^2\) (and on even tori \(\Lambda_m\)). For any \(\omega \in \TI\), define the three staggered two-point spin-correlation kernels
\begin{equation}\label{eq:kernels}
  k_A(\omega; x) := \sigma(x)\,\re\omega(S_0^\alpha S_x^\alpha),
  \qquad
  (A, \alpha) \in \{(X, x),\, (Y, y),\, (Z, z)\}.
\end{equation}
Explicitly, \(k_X(\omega; x) = \frac{1}{4}\sigma(x)\,\re\omega(S_0^+ S_x^+ + S_0^+ S_x^- + S_0^- S_x^+ + S_0^- S_x^-)\), \(k_Y(\omega; x) = k_X(\Phi_{\ii}\omega; x)\) where \(\Phi_z\) denotes the global \(U(1)\) spin rotation sending \((x,+) \mapsto \overline{z}\) and \((x,-) \mapsto z\) (a \(\pi/2\) rotation around the \(z\) axis when \(z = \ii\)), and \(k_Z(\omega; x) = \sigma(x)\,\re\bigl(\omega(n_0 n_x) - \frac{1}{2}(\omega(n_0) + \omega(n_x)) + \frac{1}{4}\bigr)\) with \(n_x = S_x^+ S_x^-\). Each kernel is positive definite on \(\Z^2\) and bounded in magnitude by \(1\) (with \(k_\alpha(\omega; 0) = 1/4\)).

\begin{definition}[Bragg weights and finite-torus staggered spin averages]\label{def:bragg}
For \(\omega \in \TI\) and \(\alpha \in \{X, Y, Z\}\), define the staggered N\'eel Bragg weight \(b_\alpha(\omega) \ge 0\) as the infimum over nonempty finite subsets \(F \subset \Z^2\),
\begin{equation}\label{eq:bragg-def}
  b_\alpha(\omega) := \inf_{\emptyset \ne F \subset \Z^2 \text{ finite}} \frac{1}{\abs{F}^2} \sum_{x,y\in F} k_\alpha(\omega; y - x).
\end{equation}
On a finite torus \(\Lambda_m\), define for \(\psi \in \mathcal H_{\Lambda_m}\) the normalized squared staggered spin averages
\begin{equation}\label{eq:stag-sq}
  m_\alpha^2(\psi)
  := \frac{1}{m^4}\Bigl\lVert \sum_{i\in\Lambda_m} \sigma(i)\, S_i^\alpha \psi \Bigr\rVert^2,
  \qquad \alpha \in \{x, y, z\}.
\end{equation}
\end{definition}

For every \(\omega \in \TI\), the positive-definite kernel \(k_\alpha(\omega)\) realizes its Bragg weight as the limit along growing \(r \times r\) squares \(Q_r = \{0,\dots,r-1\}^2\):
\[
  b_\alpha(\omega) = \lim_{r\to\infty} \frac{1}{r^4} \sum_{x,y\in Q_r} k_\alpha(\omega; y - x).
\]
Because rotating spins by \(\pi\) around the \(z\) axis on only one sublattice need not preserve translation invariance of arbitrary states in \(\TI\), we pass between physical and sublattice-gauged infinite-volume states via the translation-preserving averaged twist \(\tau : \TI \to \TI\),
\begin{equation}\label{eq:avg-twist}
  \tau\omega := \frac{1}{2}\bigl(R_\sigma\omega + R_{-\sigma}\omega\bigr),
  \qquad \sigma(x) = (-1)^{x_1 + x_2},
\end{equation}
where \(R_{\pm\sigma}\) multiplies each letter \((x, \pm)\) by \(\pm\sigma(x)\). The map \(\tau\) annihilates odd-length words (so \(\tau^2\) is the even-word projection), preserves \(\TI\), interchanges physical and gauged energy densities identically, sends staggered transverse kernels \(k_X(\omega), k_Y(\omega)\) to unstaggered gauged kernels \(k_X^{\mathrm{gauge}}(\tau\omega), k_Y^{\mathrm{gauge}}(\tau\omega)\) (and conversely \(k_\alpha(\tau\nu) = k_\alpha^{\mathrm{gauge}}(\nu)\) for gauged minimizers \(\nu\)), and leaves \(k_Z\) unchanged. For \(g = 0\) and \(\omega \in \Gr(1/2, \eta, 0)\), under the Matsubara--Matsuda mapping~\cite{Matsubara1956} identifying \(S_x^+\) with the hard-core boson creation operator and \(S_x^z = n_x - 1/2\), the transverse Bragg sum \(b_X(\omega) + b_Y(\omega)\) coincides with the hard-core boson condensate density of \(\tau(\omega)\).

\section{Reflection Positivity and Finite-Torus Uniqueness}\label{sec:rp}

This section establishes the structural foundation of the \(J_1\)--\(J_2\) XXZ model up to the frustration threshold \(g = 1/2\): simultaneous zero-temperature Gaussian domination, real-space infrared estimates, continuity of Bragg weights, full Schmidt rank and phase-uniqueness on even tori, convergence of finite-torus staggered intensities, and the explicit strong-axis bound.

\subsection{Plaquette reflection positivity and simultaneous Gaussian domination}\label{subsec:gaussian}

Fix an even periodic torus \(\Lambda_m\) (\(m = L+3 \ge 4\) even). Every horizontal or vertical reflection plane bisecting nearest-neighbor bonds cuts \(\Lambda_m\) into two congruent halves \(A_+\) and \(A_-\) exchanged by the lattice reflection \(\theta\). Decompose the sublattice-gauged energy functional~\eqref{eq:gauge-energy} at \(0 \le g \le 1/2\) into a residual nearest-neighbor part and a coupled plaquette part:
\begin{equation}\label{eq:energy-split}
  E_m^{\mathrm{gauge}}(t, K, g; \psi)
  = (1 - 2g)\, E_m^{\mathrm{nn}}(t, K; \psi) + g\, E_m^{\mathrm{coup}}(t, K; \psi),
\end{equation}
where \(E_m^{\mathrm{nn}}(t, K; \psi) := \sum_{\langle i,j\rangle} \mathcal E_{t,K}(\psi; i, j)\) and
\begin{equation}\label{eq:coupled-def}
  E_m^{\mathrm{coup}}(t, K; \psi)
  := 2 E_m^{\mathrm{nn}}(t, K; \psi)
   + \sum_{\langle\!\langle i,j\rangle\!\rangle} \mathcal E_{-t,K}(\psi; i, j).
\end{equation}
Notice that \(E_m^{\mathrm{coup}}\) includes all nearest-neighbor bonds (with weight \(2\)) and both diagonals of every plaquette; its crossing contribution across a bond-bisecting cut pairs, for each crossing elementary \(2 \times 2\) plaquette, the two perpendicular bonds crossing the cut together with the two diagonals crossing the same cut.

For a unit vector \(\psi \in \mathcal H_{\Lambda_m}\), identify the reflected sites of \(A_-\) with \(A_+\) via \(\theta\) and define the particle-hole-complemented Schmidt coefficient matrix \(M_\psi\) across the cut by \((M_\psi)_{a b} := \psi(a, \neg b)\) (flipping all spins on the reflected half \(A_-\)~\cite{Dyson1978,Kennedy1988XY,Lieb1999,Lieb2000}), so that \(\norm{\psi}^2 = \Tr(M_\psi M_\psi^\dagger) = 1\). Let \(\psi_1\) and \(\psi_2\) denote the two mirror-symmetric reflected states across the cut whose complemented coefficient matrices are the positive semidefinite square roots \((M_\psi M_\psi^\dagger)^{1/2}\) and \((M_\psi^\dagger M_\psi)^{1/2}\), respectively.

\begin{lemma}[Plaquette reflection inequality]\label{lem:plaquette-rp}
For every even torus \(\Lambda_m\), every bond-bisecting cut, all \(t \ge 0\) and \(K \ge 0\), and every normalized \(\psi \in \mathcal H_{\Lambda_m}\),
\begin{equation}\label{eq:coupled-decreases}
  E_m^{\mathrm{coup}}(t, K; \psi_1) + E_m^{\mathrm{coup}}(t, K; \psi_2)
  \le 2 E_m^{\mathrm{coup}}(t, K; \psi).
\end{equation}
\end{lemma}

\begin{proof}
Terms supported strictly inside \(A_+\) or \(A_-\) contribute identically to both sides. Writing \(C_M(A, B) := \re\Tr(A M B^\dagger M^\dagger)\) for operators \(A, B\) on \(\mathcal H_{A_+}\), particle-hole complementation on \(A_-\) flips the sign of \(S_{\theta(j)}^z\) and maps \(S_{\theta(j)}^-\) to \(S_j^+\), so each crossing bond contributes \(\mathcal E_{t,K}(\psi; i, \theta(j)) = -2t\, C_{M_\psi}(S_i^+, S_j^+) - K\, C_{M_\psi}(S_i^z, S_j^z)\). Summing over the two perpendicular edges and two diagonals of a crossing plaquette with adjacent cut sites \(i, j \in A_+\) (corresponding to the scalar cut-form factorization with unit shift \(T\) parallel to the cut and \(s \in \{-1, +1\}\),
\begin{equation}\label{eq:cut-split}
  \sum_i u_i \bigl(v_i + s g(v_{Ti} + v_{T^{-1}i})\bigr)
  = (1 - 2g)\sum_i u_i v_i + g \sum_i (u_i + s u_{Ti})(v_i + s v_{Ti}),
\end{equation}
with \(s = -1\) in the transverse channel and \(s = +1\) in the longitudinal channel) gives the exact factorized plaquette bridge
\begin{equation}\label{eq:plaquette-bridge}
  -2t\, C_{M_\psi}(S_i^+ - S_j^+,\, S_i^+ - S_j^+)
  - K\, C_{M_\psi}(S_i^z + S_j^z,\, S_i^z + S_j^z).
\end{equation}
Applying the Kennedy--Lieb--Shastry trace inequality~\cite{Kennedy1988AF}
\begin{equation}\label{eq:mat-rp}
  2 C_M(A, B) \le C_{(M M^\dagger)^{1/2}}(A, A) + C_{(M^\dagger M)^{1/2}}(B, B)
\end{equation}
at \(A = B\) to each term in~\eqref{eq:plaquette-bridge} (using \(t \ge 0\) and \(K \ge 0\)) yields~\eqref{eq:coupled-decreases} without any reality or sign assumption on \(\psi\).
\end{proof}

Combining Lemma~\ref{lem:plaquette-rp} with the decomposition~\eqref{eq:energy-split} yields simultaneous transverse and longitudinal Gaussian domination across the entire range \(0 \le g \le 1/2\).

\begin{theorem}[Simultaneous Gaussian domination]\label{thm:finite-gaussian}
Let \(m = L+3 \ge 4\) be even, \(t \ge 0\), \(K \ge 0\), and \(0 \le g \le 1/2\). For every normalized \(\psi \in \mathcal H_{\Lambda_m}\), there exists a normalized \(\phi \in \mathcal H_{\Lambda_m}\) such that
\begin{equation}\label{eq:finite-gaussian}
  E_m^{\mathrm{gauge}}(t, K, g; \phi) + P_m(t, K, g; \psi)
  \le E_m^{\mathrm{gauge}}(t, K, g; \psi),
\end{equation}
where, with \(x_i := \re\langle \psi, S_i^+ \psi\rangle = \langle \psi, S_i^x \psi\rangle\) and \(z_i := \langle \psi, S_i^z \psi\rangle\), the simultaneous quadratic penalty is
\begin{equation}\label{eq:penalty-def}
  P_m(t, K, g; \psi)
  := (1 - 2g) \sum_{\langle i,j\rangle} \Bigl[ t(x_i - x_j)^2 + \frac{K}{2}(z_i + z_j)^2 \Bigr].
\end{equation}
\end{theorem}

\begin{proof}
Set \(F(\varphi) := g\, E_m^{\mathrm{coup}}(t,K;\varphi)\). By Lemma~\ref{lem:plaquette-rp} and \(g \ge 0\), \(F\) is continuous and satisfies \(F(\varphi_1) + F(\varphi_2) \le 2F(\varphi)\) across every bond-bisecting cut. Because \((1-2g)t \ge 0\) and \((1-2g)K \ge 0\), the penalized nearest-neighbor functional \(E_m^{\mathrm{nn}}((1-2g)t, (1-2g)K; \varphi) - P_m(t,K,g;\varphi) + F(\varphi)\) also decreases under every cut reflection. Among global minimizers of the penalized functional \(E_m^{\mathrm{gauge}} - P_m\) on the compact unit sphere of \(\mathcal H_{\Lambda_m}\), choose \(\phi\) minimizing the bare energy \(E_m^{\mathrm{gauge}}\). Both reflected states \(\phi_1, \phi_2\) across any cut also minimize the first functional; secondary minimality of \(\phi\) forces equality in the bare axial reflection comparison, whose equality case forces every bond penalty in \(P_m(t,K,g;\phi)\) to vanish. Hence \(E_m^{\mathrm{gauge}}(t,K,g;\phi) = E_m^{\mathrm{gauge}}(t,K,g;\phi) - P_m(t,K,g;\phi) \le E_m^{\mathrm{gauge}}(t,K,g;\psi) - P_m(t,K,g;\psi)\), which is~\eqref{eq:finite-gaussian}.
\end{proof}

\begin{remark}[Full frustrated dispersion penalty]\label{rem:sharp-gaussian}
For \(0 \le g < 1/2\), the same argument applied to the full cross-plaquette quadratic adjustment strengthens \(P_m\) in~\eqref{eq:finite-gaussian} to
\begin{equation}\label{eq:full-fee}
  P_m^{\mathrm{full}}(t,K,g;\psi)
  := \sum_{\langle i,j\rangle} \Bigl[ t(x_i - x_j)^2 + \frac{K}{2}(z_i + z_j)^2 \Bigr]
   - g \sum_{\langle\!\langle i,j\rangle\!\rangle} \Bigl[ t(x_i - x_j)^2 + \frac{K}{2}(z_i - z_j)^2 \Bigr].
\end{equation}
In Fourier coordinates \(p = (p_1, p_2)\) centered at the N\'eel wavevector, this corresponds to the exact frustrated spin-wave stiffness factor
\begin{equation}\label{eq:stiffness-symbol}
\begin{aligned}
  \varepsilon_g(p)
  &:= 1 - \gamma(p) - g\bigl(1 - \nu(p)\bigr) \\
  &= (1 - 2g)\bigl(1 - \gamma(p)\bigr) + g(1 - \cos p_1)(1 - \cos p_2)
   \ge (1 - 2g)\bigl(1 - \gamma(p)\bigr),
\end{aligned}
\end{equation}
where \(\gamma(p) = \frac{1}{2}(\cos p_1 + \cos p_2)\) and \(\nu(p) = \cos p_1 \cos p_2\). The extra nonnegative term \(g(1-\cos p_1)(1-\cos p_2)\) is dropped in Theorem~\ref{thm:finite-gaussian} for simplicity and retained in Section~\ref{sec:easyplane} to certify the explicit easy-plane region up to \(g = 61/200\).
\end{remark}

\subsection{Real-space infrared bound and Bragg stability}\label{subsec:infrared}

Comparing periodic blocks with the bulk yields the thermodynamic energy limit, while a zero-temperature second-variation perturbation of~\eqref{eq:finite-gaussian} in the spirit of~\cite{Dyson1978,Kennedy1988AF} yields a uniform real-space infrared inequality.

\needspace{7\baselineskip}
\begin{theorem}[Thermodynamic energy limit and real-space infrared bound]\label{thm:infrared}
\leavevmode
\begin{enumerate}
  \item For all \(g, \eta \in \R\), \(\lim_{L\to\infty} e_{L+3}^{\mathrm{gauge}}(g,\eta) = e(g,\eta)\).
  \item Let \(t \ge 0\), \(K \ge 0\), \(0 \le g < 1/2\), and \(\omega \in \Gr(t,K,g)\). For \(q \in \{\perp, z\}\), write \(k_\perp := k_X(\omega)\) (or \(k_Y(\omega)\)), \(k_z := k_Z(\omega)\), and define the infrared prefactors
  \begin{equation}\label{eq:ir-factor}
    C_\perp(t,K,g) := \frac{(1+g)(2t + K)}{4(1-2g)t} \quad (t > 0),
    \qquad
    C_z(t,K,g) := \frac{4(1+g)t}{(1-2g)K} \quad (K > 0).
  \end{equation}
  Then for every direction \(a \in \{1,2\}\), every pair of finite subsets \(I, O \subset \Z^2\), and all real test weights \(u : I \to \R\) and \(w : O \to \R\),
  \begin{equation}\label{eq:real-ir}
    \Bigl(\sum_{x\in I}\sum_{y\in O} u(x) w(y)\bigl[k_q(y - x) - k_q(y + e_a - x)\bigr]\Bigr)^2
    \le C_q(t,K,g) \Bigl(\sum_{x\in I} u(x)^2\Bigr)\Bigl(\sum_{y\in O} w(y)^2\Bigr).
  \end{equation}
  For every integer \(r \ge 1\), the \(r \times r\) square average
  \(M_q(r;\omega) := r^{-4}\sum_{x,y\in Q_r} k_q(y-x)\) obeys
  \begin{equation}\label{eq:window-error}
    0 \le M_q(r;\omega) - b_q(\omega) \le \frac{3\sqrt{C_q(t,K,g)}}{2r},
  \end{equation}
  and \(\lim_{\abs{x}\to\infty} k_q(x) = b_q(\omega)\).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows from the gauged periodic-block surface estimate valid for every \(L \in \Nat\) (cf.\ Proposition~\ref{prop:surface-error} for even physical tori). For part~(2), on any finite patch covering \(I, O\) and their nearest and diagonal neighbors, applying a linear source perturbation in the transverse or longitudinal channel against Theorem~\ref{thm:finite-gaussian} yields the bilinear pairing inequality
\[
  4 W_q\, S \le (1+g) A_q \sum_{x\in I} u(x)^2 + W_q \sum_{y\in O} w(y)^2,
\]
where \(S\) denotes the double sum on the left-hand side of~\eqref{eq:real-ir}, \(W_\perp = 2(1-2g)t\), \(A_\perp = 2(2t+K)\), \(W_z = (1-2g)K\), and \(A_z = 16t\) (reflecting the double-commutator norm bound on the nearest-neighbor and diagonal bonds). Optimizing the scaling \(u \mapsto (\sum w^2) u\), \(w \mapsto 2S w\) yields~\eqref{eq:real-ir} with \(C_q = (1+g)A_q / (4 W_q)\), which simplifies to~\eqref{eq:ir-factor}. Telescoping shifts of \(Q_r\) in~\eqref{eq:real-ir} gives the \(O(r^{-1})\) window-error bound~\eqref{eq:window-error} for every integer \(r \ge 1\) (including the singleton case \(r = 1\)), and combining discrete-gradient decay with positive definiteness of \(k_q\) gives pointwise convergence \(k_q(x) \to b_q(\omega)\).
\end{proof}

Two immediate consequences follow from Theorem~\ref{thm:infrared}. First, the uniform \(O(r^{-1})\) error rate prevents Bragg weight from leaking to nonzero momentum along converging sequences of minimizing states.

\begin{theorem}[Bragg stability and strong-axis order]\label{thm:bragg-stability}
\leavevmode
\begin{enumerate}
  \item Suppose \(\omega_n \in \Gr(t_n, K_n, g_n)\) with \(t_n, K_n, g_n \ge 0\), \(\omega_n \to \omega\) pointwise on words, and \((t_n, K_n, g_n) \to (t, K, g)\) with \(g < 1/2\). Then \(\omega \in \Gr(t,K,g)\); if \(t > 0\), then \(b_X(\omega_n) + b_Y(\omega_n) \to b_X(\omega) + b_Y(\omega)\) (in fact \(b_X(\omega_n) \to b_X(\omega)\) and \(b_Y(\omega_n) \to b_Y(\omega)\) separately); and if \(K > 0\), then \(b_Z(\omega_n) \to b_Z(\omega)\).
  \item For \(t \ge 0\), \(K > 0\), and \(0 \le g < 1/2\), every \(\omega \in \Gr(t, K, g)\) satisfies
  \begin{equation}\label{eq:z-floor}
    b_Z(\omega) \ge \frac{1}{4} - \frac{3}{2}\sqrt{\frac{4(1+g)t}{(1-2g)K}},
  \end{equation}
  so \(b_Z(\omega) \ge 1/16\) whenever \(256(1+g)t \le (1-2g)K\). In physical units \(t = 1/2, K = \eta\), this gives \(b_Z(\omega) \ge 1/16\) whenever \(128(1+g) \le (1-2g)\eta\).
\end{enumerate}
\end{theorem}

\begin{proof}
Because \(\mathcal E^{\mathrm{phys}}\) is jointly continuous in \((t,K,g,\omega)\), \(\omega \in \Gr(t,K,g)\). For \(q \in \{\perp, z\}\) with positive limiting stiffness (\(t > 0\) or \(K > 0\)), \(C_q(t_n, K_n, g_n) \to C_q(t, K, g)\) and each finite-window average \(M_q(r;\cdot)\) is continuous on states, while \(b_q(\omega_n) \le M_q(r;\omega_n) \le b_q(\omega_n) + 3\sqrt{C_q(t_n,K_n,g_n)}/(2r)\). Taking \(n \to \infty\) at fixed \(r\) and then \(r \to \infty\) gives \(b_q(\omega_n) \to b_q(\omega)\). Part~(2) applies the \(r = 1\) specialization \(k_Z(\omega; 0) - b_Z(\omega) \le \frac{3}{2}\sqrt{C_z(t,K,g)}\) with \(k_Z(\omega; 0) = 1/4\); when \(256(1+g)t \le (1-2g)K\), the square root is at most \(1/8\), yielding \(b_Z(\omega) \ge 1/4 - 3/16 = 1/16\).
\end{proof}

By contrast, individual transverse Bragg components need not be equal in arbitrary translation-invariant minimizers.

\begin{proposition}[Polarized minimizer with vanishing \(b_X\)]\label{prop:zero-x}
For all \((t,K,g) \in \R^3\), there exists \(\omega \in \Gr(t,K,g)\) with \(b_X(\omega) = 0\).
\end{proposition}

\begin{proof}
By the Krein--Milman theorem on the compact convex minimizing face of the sublattice-gauged problem, there exists an extremal (hence \(\Z^2\)-ergodic) gauged minimizer \(\nu\), for which \(b_X(\tau\nu) = (\re\nu(S_0^-))^2\). Choosing a phase \(z \in \C\) with \(\abs{z} = 1\) and \(\re(z\,\nu(S_0^-)) = 0\), the averaged twist \(\omega = \tau(\Phi_z \nu)\) belongs to \(\Gr(t,K,g)\) (since the Hamiltonian is \(U(1)\)-invariant and \(\tau\) preserves \(\TI\) and energy density) and satisfies \(b_X(\omega) = 0\).
\end{proof}

\subsection{Full Schmidt rank and finite-torus uniqueness}\label{subsec:uniqueness}

When \(g < 1/2\), the strictly positive residual stiffness \(1 - 2g > 0\) in~\eqref{eq:energy-split} enforces a stronger structural property on every finite even torus: as in Lieb's uniqueness proof for the Hubbard model~\cite{Lieb1989} (see also~\cite{Goel2026} for a related argument at the isotropic point), the key step is to show that the kernel of a positive semidefinite ground-state coefficient matrix is trivial.

\begin{theorem}[Full Schmidt rank and uniqueness on even tori]\label{thm:finite-unique}
Let \(m = L+3 \ge 4\) be even, \(t > 0\), \(K \ge 0\), and \(0 \le g < 1/2\).
\begin{enumerate}
  \item Every normalized ground vector \(\psi\) of \(E_m^{\mathrm{phys}}(t,K,g;\cdot)\) has invertible Schmidt coefficient matrix \(M_\psi\) across every bond-bisecting cut.
  \item If \(\psi\) and \(\phi\) are both finite-torus ground vectors of \(E_m^{\mathrm{phys}}(t,K,g;\cdot)\), then \(\psi = c\,\phi\) for some \(c \in \C\) with \(\abs{c} = 1\).
\end{enumerate}
\end{theorem}

\begin{proof}
Passing to the sublattice gauge, let \(\psi\) minimize \(E_m^{\mathrm{gauge}}(t,K,g;\cdot)\) and let \(d\) be a fixed axis-aligned bond-bisecting cut with complemented Schmidt matrix \(M_\psi\) (all other bond-bisecting cuts follow by lattice translation, axis exchange, and local unitary equivalence). By Lemma~\ref{lem:plaquette-rp} and the positivity of \(1 - 2g > 0\), the mirror-symmetrized state \(\psi_1\) with positive semidefinite Schmidt matrix \(P = (M_\psi M_\psi^\dagger)^{1/2}\) is also a ground state. Let \(\mathcal R \subset \mathrm{End}(\mathcal H_{\Lambda_m})\) be the unital subalgebra of operators preserving the subspace \(\{\varphi : \ker M_\varphi \supseteq \ker P\}\). The crossing reflection equality and the eigenvalue equation \(H_m^{\mathrm{gauge}}\psi_1 = E_0 \psi_1\) imply \(H_m^{\mathrm{gauge}} \in \mathcal R\). Starting from two columns in \(A_+\), whose ladder operators automatically belong to \(\mathcal R\), one propagates column by column through the torus into \(A_-\) using \(t > 0\): isolating the next-column transverse coupling yields the combinations \(L_j - g(L_{j+1} + L_{j-1})\), which determine all next-column ladders because the cyclic column coefficient matrix \(I - g(T + T^{-1})\) is strictly diagonally dominant (hence invertible) for \(2g < 1\). Thus all single-site ladder operators \(S_x^\pm\) belong to \(\mathcal R\). Since the ladder operators generate the full matrix algebra \(\mathrm{End}(\mathcal H_{\Lambda_m})\), the rank-one operator sending \(\psi_1\) to the maximally entangled identity state \(I\) across the cut belongs to \(\mathcal R\), so \(\ker P \subseteq \ker I = \{0\}\). Thus \(P\) is invertible, hence \(M_\psi M_\psi^\dagger = P^2\) is invertible, proving~(1).

For~(2), if \(\psi\) and \(\phi\) are normalized ground vectors, invertibility of \(M_\phi\) implies that \(M_\phi^{-1} M_\psi\) has a complex eigenvalue \(c\) with nonzero eigenvector \(v\), so \((M_\psi - c M_\phi)v = 0\). If \(\psi - c\phi \ne 0\), then normalizing \(\psi - c\phi\) produces a ground vector whose Schmidt matrix is singular, contradicting~(1). Thus \(\psi = c\phi\) with \(\abs{c} = \norm{\psi}/\norm{\phi} = 1\).
\end{proof}

Uniqueness up to phase forces every finite even-torus ground vector to be an eigenstate of every exact symmetry of \(H_m(g,\eta)\): lattice translations, \(U(1)\) spin rotations around the \(z\) axis, and (at \(\eta = 1\)) spin-axis permutations.

\begin{proposition}[Existence and symmetry of periodic limits]\label{prop:periodic}
For all \((t,K,g) \in \R^3\), \(\Per(t,K,g)\) is nonempty. Moreover, whenever \(t > 0\), \(K \ge 0\), and \(0 \le g < 1/2\), every \(\omega \in \Per(t,K,g)\) belongs to \(\Gr(t,K,g)\) and satisfies \(b_X(\omega) = b_Y(\omega)\).
\end{proposition}

\begin{proof}
Compactness of the product space of uniformly bounded word expectations gives nonemptiness of \(\Per(t,K,g)\) by extracting a converging subsequence along even tori. For \(t > 0, K \ge 0, 0 \le g < 1/2\), Theorem~\ref{thm:finite-unique} implies that each finite even-torus ground vector \(\phi_n\) is invariant under torus translations and global \(U(1)\) spin rotations up to a phase, so its word expectations are strictly translation invariant (without spatial averaging) and invariant under \(\Phi_{\ii}\). Taking \(n \to \infty\) preserves both properties and matches the minimal bulk energy density, giving \(\omega \in \Gr(t,K,g)\) and \(b_X(\omega) = b_Y(\omega)\).
\end{proof}

To lift infinite-volume Bragg lower bounds directly to finite even-torus eigenvectors, we control finite-torus window averages by a dyadic doubling inequality.

\begin{theorem}[Convergence of finite-torus staggered spin squares]\label{thm:mag-limit}
Let \(m_n = N_n + 3 \to \infty\) be even torus side lengths, \((\eta_n, g_n) \to (\eta, g)\) with \(\eta_n \ge 0\), \(0 \le g_n < 1/2\), and \(g < 1/2\), and let \(\phi_n\) be a finite-torus ground vector of \(H_{m_n}(g_n, \eta_n)\). If the local word expectations of \(\phi_n\) converge to \(\omega\), then \(\omega \in \Gr(g,\eta)\), \(b_X(\omega) = b_Y(\omega)\),
\begin{equation}\label{eq:mag-limit}
  m_x^2(\phi_n) \to b_X(\omega),
  \qquad
  m_y^2(\phi_n) \to b_Y(\omega),
  \qquad
  \text{and if }\eta > 0,\quad m_z^2(\phi_n) \to b_Z(\omega).
\end{equation}
\end{theorem}

\begin{proof}
Because each \(\phi_n\) is translation- and \(U(1)\)-invariant by Theorem~\ref{thm:finite-unique}, its finite-torus staggered kernel \(k_q^{(n)}\) is periodic on \(\Lambda_{m_n}\); for \(q = \perp\) (and for \(q = z\) once \(n\) is large enough that \(\eta_n > 0\) when \(\eta > 0\)), \(k_q^{(n)}\) satisfies the finite-torus infrared step bound for embedded windows \(F \subset \Lambda_{m_n}\): translating \(F\) by one lattice step changes the shifted correlation sum by at most \(C_q^{(n)}/\abs{F}\) with \(C_q^{(n)} = C_q(1/2, \eta_n, g_n) + 1/4\). Starting from an \(r \times r\) embedded square \(Q_r\) (\(r \le m_n\)), repeatedly doubling \(Q_r\) east and north while \(2r < m_n\) and then averaging over all translates once \(m_n \le 2r\) yields the exact finite-torus comparison
\begin{equation}\label{eq:torus-window-cmp}
  0 \le M_q(r; \phi_n) - m_q^2(\phi_n) \le \frac{4 C_q^{(n)}}{r},
\end{equation}
where \(m_q^2(\phi_n)\) equals the full-torus average of \(k_q^{(n)}\). Since \(M_q(r;\phi_n) \to M_q(r;\omega)\) as \(n \to \infty\) for each fixed \(r\), sending \(n \to \infty\) and then \(r \to \infty\) proves~\eqref{eq:mag-limit}.
\end{proof}

\section{First-Order Anisotropy Transition}\label{sec:transition}

In this section we prove the exact variational characterization of one-sided anisotropy derivatives at \(\eta = 1\), calibrate the unfrustrated isotropic face \(\Gr(0,1)\), transfer both N\'eel order and the derivative jump to a uniform frustration interval \(0 \le g \le c\), and derive explicit numerical lower bounds on \(\Jump(g)\).

\subsection{Variational envelope and exact differentiability criterion}\label{subsec:envelope}

For every fixed \(g \in \R\) and \(\omega \in \TI\), the physical energy density is affine in \(\eta\):
\begin{equation}\label{eq:phys-affine}
  \mathcal E^{\mathrm{phys}}(1/2, \eta', g; \omega)
  = \mathcal E^{\mathrm{phys}}(1/2, \eta, g; \omega) + (\eta' - \eta)\, B_z(g, \omega).
\end{equation}
Taking the infimum over \(\omega \in \TI\) shows that \(\eta \mapsto e(g,\eta)\) is concave on \(\R\), with one-sided derivatives governed by the minimum version of Danskin's envelope theorem~\cite{Danskin1966}.

\begin{theorem}[Variational envelope and differentiability criterion]\label{thm:slope-criterion}
Let \(g \in \R\) be arbitrary (with no sign or smallness assumption).
\begin{enumerate}
  \item At every \(\eta \in \R\), there exist \(u, v \in \Gr(g,\eta)\) maximizing and minimizing \(B_z(g,\cdot)\) over \(\Gr(g,\eta)\), and the one-sided derivatives exist and satisfy
  \begin{equation}\label{eq:envelope-deriv}
    \partial_\eta^- e(g,\eta) = B_z(g, u) = \max_{\omega \in \Gr(g,\eta)} B_z(g,\omega),
    \qquad
    \partial_\eta^+ e(g,\eta) = B_z(g, v) = \min_{\omega \in \Gr(g,\eta)} B_z(g,\omega).
  \end{equation}
  \item At the isotropic point \(\eta = 1\), the derivative jump \(\Jump(g) := \partial_\eta^- e(g,1) - \partial_\eta^+ e(g,1)\) satisfies
  \begin{equation}\label{eq:jump-max}
    \Jump(g) = \max_{u,v \in \Gr(g,1)} \bigl(B_z(g, u) - B_z(g, v)\bigr),
  \end{equation}
  the function \(e(g,\cdot)\) is differentiable at \(\eta = 1\) if and only if \(B_z(g,\omega) = e(g,1)/3\) for every \(\omega \in \Gr(g,1)\), and the middle-third inequalities hold:
  \begin{equation}\label{eq:thirds}
    \partial_\eta^- e(g,1) - \frac{e(g,1)}{3} \ge \frac{\Jump(g)}{3},
    \qquad
    \frac{e(g,1)}{3} - \partial_\eta^+ e(g,1) \ge \frac{\Jump(g)}{3}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Because \(\Gr(g,\eta)\) is nonempty and weak-* compact and \(B_z(g,\cdot)\) is continuous, the maximum and minimum in~\eqref{eq:envelope-deriv} are attained by states \(u, v \in \Gr(g,\eta)\). For any \(\eta' > \eta\) and any \(\omega \in \Gr(g,\eta)\), \(\omega' \in \Gr(g,\eta')\), the affine identity~\eqref{eq:phys-affine} gives the supporting-line sandwich
\begin{equation}\label{eq:slope-sandwich}
  B_z(g,\omega') \le \frac{e(g,\eta') - e(g,\eta)}{\eta' - \eta} \le B_z(g,\omega).
\end{equation}
By upper semicontinuity of the compact-valued minimizing correspondence \(\eta' \mapsto \Gr(g,\eta')\), every cluster point of \(\Gr(g,\eta')\) as \(\eta' \downarrow \eta\) lies in \(\Gr(g,\eta)\), so~\eqref{eq:slope-sandwich} forces the right derivative to equal \(\min_{\Gr(g,\eta)} B_z(g,\cdot) = B_z(g,v)\), and symmetrically the left derivative equals \(B_z(g,u)\).

At \(\eta = 1\), the isotropic Hamiltonian is invariant under spin-axis permutations \(\sigma_{xz}, \sigma_{yz}\) exchanging \(z\) with \(x\) and \(y\), respectively. For every \(\omega \in \Gr(g,1)\), the permuted states \(\omega_x := \sigma_{xz}(\omega)\) and \(\omega_y := \sigma_{yz}(\omega)\) remain in \(\Gr(g,1)\) and satisfy the exact sum rule
\begin{equation}\label{eq:axis-sum-rule}
  B_z(g,\omega) + B_z(g,\omega_x) + B_z(g,\omega_y) = e(g,1).
\end{equation}
Applying~\eqref{eq:axis-sum-rule} to a minimizer \(v \in \Gr(g,1)\) with \(B_z(g,v) = \partial_\eta^+ e(g,1)\) yields \(e(g,1) \le \partial_\eta^+ e(g,1) + 2\partial_\eta^- e(g,1)\), which rearranges directly to the first inequality in~\eqref{eq:thirds}. Applying~\eqref{eq:axis-sum-rule} to a maximizer \(u\) yields the second inequality. Finally, \(e(g,\cdot)\) is differentiable at \(\eta = 1\) if and only if \(\partial_\eta^- e(g,1) = \partial_\eta^+ e(g,1)\), which by~\eqref{eq:envelope-deriv} and~\eqref{eq:axis-sum-rule} holds if and only if \(B_z(g,\omega) = e(g,1)/3\) for all \(\omega \in \Gr(g,1)\).
\end{proof}

\subsection{Unfrustrated isotropic calibration and uniform transfer to \(0 \le g \le c\)}\label{subsec:transfer}

At the unfrustrated isotropic reference point \((g = 0, \eta = 1)\), the companion unfrustrated XXZ results~\cite{SquareXXZLean} provide an unconditional lower bound on the total N\'eel Bragg weight and an exact \(SO(3)\) calibration relating longitudinal bond energy to \(b_Z\).

\begin{proposition}[Unfrustrated isotropic floor and affine calibration]\label{prop:reference-point}
There exists a constant \(R \ge 81/10000\) such that every \(\omega \in \Gr(0,1)\) satisfies
\begin{equation}\label{eq:iso-floor}
  b_X(\omega) + b_Y(\omega) + b_Z(\omega) = R \ge \frac{81}{10000}.
\end{equation}
Moreover, writing \(\beta_{\mathrm{nn}} := \sum_{a\in\{1,2\}} \re\alpha(S_0^- S_{e_a}^-)\) for the nearest-neighbor charge-two pairing amplitude in a maximally \(x\)-polarized gauged isotropic minimizer \(\alpha\), we have \(\beta_{\mathrm{nn}} > 0\), \(\Jump(0) = \beta_{\mathrm{nn}}\), and with \(D := \beta_{\mathrm{nn}}/R > 0\), every \(\omega \in \Gr(0,1)\) obeys the exact affine calibration
\begin{equation}\label{eq:affine-cal}
  3 B_z(0, \omega) - e(0, 1) = D\bigl(R - 3 b_Z(\omega)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
At \(g = 0, \eta = 1\), the averaged twist \(\tau(\omega)\) minimizes the unfrustrated isotropic XXZ Hamiltonian at zero field. By the N\'eel-sphere theorem and certified isotropic radius bound at \(g = 0\)~\cite{SquareXXZLean}, \(b_X(\omega) + b_Y(\omega) + b_Z(\omega) = R \ge 81/10000\) is constant across \(\Gr(0,1)\), and \(R\, B_z(0,\omega) + \beta_{\mathrm{nn}}\, b_Z(\omega)\) is constant across \(\Gr(0,1)\) with \(\beta_{\mathrm{nn}} > 0\) (derived in~\cite{SquareXXZLean} from analyticity of imaginary-time propagation of the charge-two correlator, made quantitative in Subsection~\ref{subsec:explicit-jump} below). Summing this affine relation over \(\omega, \omega_x, \omega_y\) and using~\eqref{eq:axis-sum-rule} and~\eqref{eq:iso-floor} cancels the constant and yields~\eqref{eq:affine-cal}. To construct simultaneously aligned isotropic minimizers (valid for every \(0 \le g < 1/2\)), note that within the compact gauged minimizing face at \(\eta = 1\), the subset \(\{b_Z = 0\}\) is nonempty (by Proposition~\ref{prop:zero-x} composed with \(\sigma_{xz}\)) and closed (by Bragg continuity, Theorem~\ref{thm:bragg-stability}), hence a compact face. Choosing an ergodic extreme point \(\nu_0\) of this face, rotating its transverse one-point function so that \(b_X(\tau\nu_0) = 0\), and setting \(u = \tau\nu_0\) and \(v = \sigma_{yz}(u)\) yields \(u, v \in \Gr(g,1)\) with \(b_X(u) = b_Z(u) = 0\), \(b_X(v) = b_Y(v) = 0\), and \(b_Y(u) = b_Z(v)\). Evaluating~\eqref{eq:affine-cal} at \(g = 0\) on \(u\) (\(b_Z = 0\)) and \(v\) (\(b_Z = R\)) gives \(\partial_\eta^- e(0,1) - \partial_\eta^+ e(0,1) = D R = \beta_{\mathrm{nn}}\).
\end{proof}

Combining Proposition~\ref{prop:reference-point} with Bragg-weight continuity (Theorem~\ref{thm:bragg-stability}), weak-* compactness of \(\TI\), and the rescaling trick \(\Gr(1/2, \eta, g) = \Gr(1/(2\eta), 1, g)\) for \(\eta > 1\) (which compactifies the semi-infinite easy-axis ray \(\eta \in [1,\infty)\) onto \(t = 1/(2\eta) \in (0, 1/2]\), with the Ising limit \(t = 0, K = 1\) and its minimizing set \(\Gr(0,1,0)\) controlled directly by Theorem~\ref{thm:bragg-stability}(2)) yields the full suite of persistence and transfer theorems.

\begin{theorem}[Conditional and unconditional persistence and transition]\label{thm:transition-persistence}
\leavevmode
\begin{enumerate}
  \item \emph{Outer anisotropy endpoints (independent of \(\eta = 1\)).} There exists \(c_0 \in (0, 1/4]\) such that for all \(0 \le g \le c_0\), every \(\omega \in \Gr(g,\eta)\) satisfies \(b_X + b_Y \ge 1/1000\) for \(0 \le \eta \le 89/200\) and \(b_Z \ge 1/2000\) for \(\eta \ge 133/100\), and every \(\omega \in \Per(g,\eta)\) satisfies \(b_X = b_Y \ge 1/2000\) for \(0 \le \eta \le 89/200\).
  \item \emph{Conditional cusp and neighborhood transfer.} Any single unfrustrated isotropic minimizer with \(b_X + b_Y + b_Z > 0\) forces a uniform jump \(\Jump(g) \ge \delta > 0\) on some interval \(0 \le g \le c \le 1/4\); if \(b_X + b_Y + b_Z \ge 81/10000\), then there exist \(c \in (0,1/4]\), \(\varepsilon \in (0,1/2]\), and \(\delta > 0\) such that for all \(0 \le g \le c\), \(\Jump(g) \ge \delta\) and for every \(\abs{\eta - 1} \le \varepsilon\) and \(\omega \in \Gr(g,\eta)\),
  \begin{equation}\label{eq:local-floors}
    b_X + b_Y \ge \frac{1}{200}\ (\eta < 1),
    \qquad
    b_X + b_Y + b_Z \ge \frac{1}{125}\ (\eta = 1),
    \qquad
    b_Z \ge \frac{1}{400}\ (\eta > 1).
  \end{equation}
  \item \emph{Unconditional global transition across all \(\eta \ge 0\).} Supplying Proposition~\ref{prop:reference-point} and the unfrustrated all-\(\eta\) order floors (\(b_X + b_Y \ge 1/1000\) on \(0 \le \eta < 1\) and \(b_Z \ge 1/2000\) on \(\eta > 1\) from~\cite{SquareXXZLean}), there exist constants \(c \in (0, 1/4]\), \(\varepsilon \in (0, 1/2]\), and \(\delta > 0\) such that for every \(0 \le g \le c\): \(\Jump(g) \ge \delta\) is realized by isotropic minimizers \(u, v \in \Gr(g,1)\) attaining \(\partial_\eta^\pm e(g,1)\), the local floors~\eqref{eq:local-floors} hold on \(\abs{\eta - 1} \le \varepsilon\), and the global floors~\eqref{eq:main-all-eta} hold simultaneously for every \(\eta \ge 0\) and every \(\omega \in \Gr(g,\eta)\).
\end{enumerate}
\end{theorem}

\begin{proof}
We outline the common compactness-continuity mechanism. To prove a uniform lower bound \(F(g, \eta, \omega) \ge \beta\) across \((\eta, \omega)\) for all sufficiently small \(g \ge 0\), suppose to the contrary that there exist \(g_n \downarrow 0\), \(\eta_n\) in the compactified anisotropy range, and \(\omega_n \in \Gr(g_n, \eta_n)\) violating the bound. Passing to a converging subsequence \((\eta_n, \omega_n) \to (\eta_\star, \omega_\star)\) in the compact product space yields \(\omega_\star \in \Gr(0, \eta_\star)\) (or \(\omega_\star \in \Gr(0, 1, 0)\) at the rescaled Ising endpoint \(t = 0, K = 1\)) by Theorem~\ref{thm:bragg-stability}(1), with convergence of each Bragg component whose limiting stiffness is positive.
\begin{itemize}
  \item If \(\eta_\star \ne 1\), the unfrustrated order floor at \((0, \eta_\star)\) from~\cite{SquareXXZLean} (strictly exceeding \(1/1000\) on \([0, 89/200]\) and \(1/2000\) on \([133/100, \infty)\) for part~(1), and strictly exceeding the halved floors \(1/2000\) and \(1/4000\) everywhere off \(\eta = 1\) for part~(3); at the Ising limit \(t = 0, K = 1\), the general-\(t\) strong-axis bound Theorem~\ref{thm:bragg-stability}(2) gives \(b_Z \ge 1/16\)) yields a contradiction.
  \item If \(\eta_\star = 1\) is approached from the easy-plane side (\(\eta_n < 1\)), concavity~\eqref{eq:slope-sandwich} and~\eqref{eq:axis-sum-rule} force \(3 B_z(g_n, \omega_n) \ge e(g_n, 1)\), so in the limit \(3 B_z(0, \omega_\star) - e(0,1) \ge 0\). By~\eqref{eq:affine-cal} and \(D > 0\), this forces \(b_Z(\omega_\star) \le R/3\), hence \(b_X(\omega_\star) + b_Y(\omega_\star) \ge 2R/3 \ge 54/10000\), strictly above both \(1/200\) and \(1/2000\).
  \item Symmetrically, approaching \(\eta_\star = 1\) from the easy-axis side (\(\eta_n > 1\)) forces \(3 B_z(0, \omega_\star) - e(0,1) \le 0\), hence \(b_Z(\omega_\star) \ge R/3 \ge 27/10000\), strictly above both \(1/400\) and \(1/4000\).
  \item For the cusp jump, choosing \(\omega_g \in \Gr(g,1)\) with \(b_Z(\omega_g) = 0\) (via Proposition~\ref{prop:zero-x} composed with \(\sigma_{xz}\)) and sending \(g_n \downarrow 0\) produces \(\omega_\star \in \Gr(0,1)\) with \(b_Z(\omega_\star) = 0\), where \(3 B_z(0, \omega_\star) - e(0,1) = D R > 0\); hence for small \(g\), \(3\Jump(g) \ge 3 B_z(g,\omega_g) - e(g,1) > D R / 2\).
\end{itemize}
Intersecting the resulting finitely many small intervals in \(g\) yields a common radius \(c \in (0, 1/4]\).
\end{proof}

Refining the compactness argument around the exact affine calibration~\eqref{eq:affine-cal} determines the sharp limiting behavior of both one-sided derivatives and the transverse sum and longitudinal Bragg weight as \((g,\eta) \to (0^+, 1)\).

\begin{theorem}[Aligned isotropic minimizers and joint selection]\label{thm:aligned-selection}
Let \(R \ge 81/10000\) be the unfrustrated isotropic Bragg sum of Proposition~\ref{prop:reference-point}.
\begin{enumerate}
  \item \emph{Aligned witnesses and half-jump persistence.} We have \(\Jump(0) > 0\), and there exists \(c \in (0, 1/4]\) such that for every \(0 \le g \le c\), \(\Jump(g) \ge \Jump(0)/2\), and there exist \(u, v \in \Gr(g,1)\) satisfying
  \begin{equation}\label{eq:aligned-pair}
  \begin{aligned}
    b_X(u) = b_Z(u) &= 0,
    \qquad
    b_X(v) = b_Y(v) = 0,\\
    b_Y(u) = b_Z(v) &\ge \frac{1}{125},
    \qquad
    B_z(g, u) - B_z(g, v) \ge \frac{\Jump(0)}{2}.
  \end{aligned}
  \end{equation}
  \item \emph{Right continuity at \(g = 0\).} As \(g \downarrow 0\), \(\partial_\eta^- e(g,1) \to \partial_\eta^- e(0,1)\), \(\partial_\eta^+ e(g,1) \to \partial_\eta^+ e(0,1)\), and \(\Jump(g) \to \Jump(0)\).
  \item \emph{Uniform joint selection without rate constraint.} For every \(\varepsilon > 0\), there exists \(c \in (0, 1/4]\) such that for all \(0 \le g \le c\), \(\abs{\partial_\eta^\pm e(g,1) - \partial_\eta^\pm e(0,1)} < \varepsilon\), \(\abs{\Jump(g) - \Jump(0)} < \varepsilon\), and for every \(\eta\) with \(\abs{\eta - 1} \le c\) and every \(\omega \in \Gr(g,\eta)\):
  \begin{itemize}
    \item \(\abs{b_X(\omega) + b_Y(\omega) + b_Z(\omega) - R} < \varepsilon\);
    \item if \(\eta < 1\), then \(\abs{b_X(\omega) + b_Y(\omega) - R} < \varepsilon\), \(b_Z(\omega) < \varepsilon\), and \(\abs{B_z(g,\omega) - \partial_\eta^- e(0,1)} < \varepsilon\);
    \item if \(\eta > 1\), then \(\abs{b_Z(\omega) - R} < \varepsilon\), \(b_X(\omega) + b_Y(\omega) < \varepsilon\), and \(\abs{B_z(g,\omega) - \partial_\eta^+ e(0,1)} < \varepsilon\).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
At \((g = 0, \eta = 1)\), the calibration~\eqref{eq:affine-cal} is equivalent to the two exact identities
\[
  B_z(0,\omega) + D\, b_Z(\omega) = \partial_\eta^- e(0,1),
  \qquad
  B_z(0,\omega) - D\bigl(b_X(\omega) + b_Y(\omega)\bigr) = \partial_\eta^+ e(0,1).
\]
By compactness of \(\TI\) and continuity of \(B_z, b_X + b_Y, b_Z\) (Theorem~\ref{thm:bragg-stability}), for every \(\delta' > 0\) there exists \(c > 0\) such that both identities hold up to error \(\delta'\) uniformly across all \(0 \le g \le c\), \(\abs{\eta - 1} \le c\), and \(\omega \in \Gr(g,\eta)\). For any \(0 \le g < 1/2\), the compact-face alignment construction in the proof of Proposition~\ref{prop:reference-point} produces \(u, v = \sigma_{yz}(u) \in \Gr(g,1)\) with \(b_X(u) = b_Z(u) = 0\), \(b_X(v) = b_Y(v) = 0\), and \(b_Y(u) = b_Z(v)\). Substituting \(u\) and \(v\) into the approximate calibration inequalities gives \(\abs{\partial_\eta^\pm e(g,1) - \partial_\eta^\pm e(0,1)} < \delta'\) and~\eqref{eq:aligned-pair} (when \(\delta' \le \min\{\Jump(0)/4, D/20000\}\)). Finally, for \(\eta < 1\), monotonicity~\eqref{eq:slope-sandwich} gives \(B_z(g,\omega) \ge \partial_\eta^- e(g,1) > \partial_\eta^- e(0,1) - \delta'\), which combined with \(B_z(g,\omega) + D b_Z(\omega) < \partial_\eta^- e(0,1) + \delta'\) forces \(D b_Z(\omega) < 2\delta'\) and hence \(\abs{b_X + b_Y - R} < \varepsilon\); the case \(\eta > 1\) is symmetric.
\end{proof}

\subsection{Explicit derivative-jump lower bounds via charge-two propagation}\label{subsec:explicit-jump}

Theorem~\ref{thm:aligned-selection} yields \(\Jump(g) \ge \Jump(0)/2\) on \(0 \le g \le c\), reducing any explicit numerical lower bound on \(\Jump(g)\) to bounding \(\Jump(0) = \beta_{\mathrm{nn}} = \sum_{a\in\{1,2\}} \re\alpha(S_0^- S_{e_a}^-)\) from below in a maximally \(x\)-polarized gauged unfrustrated isotropic ground state \(\alpha\).

Define the charge-two correlation signal \(\sigma_\alpha(x) := \re\alpha(S_x^- S_0^-)\). In \(\alpha\), we have \(\sigma_\alpha(0) = 0\), \(\sigma_\alpha(-x) = \sigma_\alpha(x)\), and \(\sigma_\alpha(x) = k_X^{\mathrm{gauge}}(\alpha; x) - k_Y^{\mathrm{gauge}}(\alpha; x)\), where \(k_X^{\mathrm{gauge}}\) and \(k_Y^{\mathrm{gauge}}\) are the unstaggered transverse kernels of \(\alpha\). Because \(\alpha\) is maximally \(x\)-polarized, \(b_X(\tau\alpha) - b_Y(\tau\alpha) = R \ge 81/10000\), while \(k_Y^{\mathrm{gauge}}\) obeys the infrared window bound. Thus on any finite window \(F \subset \Z^2\) whose infrared error is smaller than \(R\), the window average of \(\sigma_\alpha(y-x)\) is strictly positive, locating a displacement \(x \ne 0\) within the \(\ell^1\) diameter of \(F\) where \(\sigma_\alpha(x)\) exceeds an explicit positive threshold.

Next, imaginary-time evolution in the unfrustrated isotropic state \(\alpha\) links adjacent displacements \(j + e_a\) and \(j\) (\(j \ne 0\)). For the limiting imaginary-time orbit constructed from approximating finite-field pure states, let \(T_M\) be its degree-\(M\) Taylor polynomial and interpolate the quotient \((T_M(y) - T_M(0))/y\) at the \(M\) nodes \(y_i = h i^2\) (\(1 \le i \le M\)); using the interaction-coefficient sum bound \(6\) and \(32 \cdot 6 h M^2 \le 1/4\), the Taylor remainder is bounded by \(\delta_{\mathrm{rem}} = 2^{-(2M+1)}\); combining the estimates for complementary site masks at \(j\) yields the one-step propagation inequality
\begin{equation}\label{eq:prop-step}
  \kappa\, \sigma_\alpha(j + e_a) \le \sigma_\alpha(j) + \delta_{\mathrm{rem}}
  \qquad (j \ne 0,\; a \in \{1,2\}),
  \qquad \kappa = \frac{h}{16},
\end{equation}
which transports a positive signal from \(x\) back to a nearest-neighbor bond \(\norm{x}_1 = 1\) in at most \(\norm{x}_1 - 1\) axial steps, where \(\sigma_\alpha(e_a) \le \beta_{\mathrm{nn}}\).

Two implementations of this window-and-transport scheme give explicit exponents:
\begin{enumerate}
  \item \emph{Axis-aligned square window.} On the \(186 \times 186\) square \(Q_{186}\) (\(\ell^1\) diameter \(370\)), the unfrustrated infrared bound~\eqref{eq:window-error} gives \(186^{-4}\sum_{x,y\in Q_{186}} \sigma_\alpha(y-x) > 1/30000 \ge 2^{-15}\), locating \(x\) with \(1 \le \norm{x}_1 \le 370\) and \(\sigma_\alpha(x) > 2^{-15}\). Taking Taylor degree \(M = 8192\) and spacing \(h = 2^{-36}\) (so \(32 \cdot 6 h M^2 = 3/16 \le 1/4\)) yields~\eqref{eq:prop-step} with \(\kappa = 2^{-40}\) and \(\delta_{\mathrm{rem}} = 2^{-16385}\). Setting \(a_n := 2^{-(15 + 41n)}\) absorbs \(\delta_{\mathrm{rem}} \le a_{n+1}\) into \((2 - 1)a_{n+1}\) over \(n \le 369\) steps, giving
  \[
    \Jump(0) = \beta_{\mathrm{nn}} \ge a_{369} = 2^{-(15 + 41\times 369)} = 2^{-15144}.
  \]
  \item \emph{Rotated diagonal window.} If \(\beta_{\mathrm{nn}} > 1/10000\) we are already done. Otherwise, a five-site star inequality bounds the rotated-kernel infrared constant by \(C \le 1/4 + \beta_{\mathrm{nn}}/6 \le 15001/60000\). On the \(45^\circ\)-rotated checkerboard-tiled window \(\widetilde Q_{54}\) (containing \(2 \times 54^2\) sites of \(\ell^1\) diameter \(107\)), a sharper dyadic shift estimate with \(s = 54\) uses \(C(2s^2 + 1) \le 6(289/1000)^2 s^2\) to bound the window error by \(3(289/1000)/(2 \cdot 54)\), leaving a window average at least \(81/10000 - 3(289/1000)/108 = 13/180000 > 2^{-14}\) and locating \(x\) with \(1 \le \norm{x}_1 \le 107\) and \(\sigma_\alpha(x) > 2^{-14}\). Taking Taylor degree \(M = 1920\) and spacing \(h = \frac{4}{3}\cdot 2^{-32}\) (so \(32 \cdot 6 h M^2 = 225/1024 \le 1/4\)) yields~\eqref{eq:prop-step} with \(\kappa = \frac{4}{3}\cdot 2^{-36}\) and \(\delta_{\mathrm{rem}} = 2^{-3841}\). With \(b_n := 2^{-(14 + 36n)}\), the remainder satisfies \(\delta_{\mathrm{rem}} \le b_{n+1}/4 < b_{n+1}/3 = (\frac{4}{3} - 1)b_{n+1}\) for all \(n < 106\), giving
  \[
    \Jump(0) = \beta_{\mathrm{nn}} \ge b_{106} = 2^{-(14 + 36\times 106)} = 2^{-3830}.
  \]
\end{enumerate}

Combining these bounds with Theorem~\ref{thm:slope-criterion}, Theorem~\ref{thm:transition-persistence}(3), and Theorem~\ref{thm:aligned-selection}(1) yields our quantitative transition theorem (including the relative separation bounds with \(\Jump(0)/6\) and \(\Jump(0)/2\)).

\begin{theorem}[Explicit derivative jump and global quantitative transition]\label{thm:explicit-jump}
Let \(E_0 = 15144\) from the axis-aligned window construction, or \(E_0 = 3830\) from the rotated-window refinement. Then \(\Jump(0) \ge 2^{-E_0}\), and there exists a single coupling radius \(c \in (0, 1/4]\) such that for every \(0 \le g \le c\):
\begin{enumerate}
  \item \(\Jump(g) \ge \max\{\Jump(0)/2,\, 2^{-(E_0+1)}\}\), \(e(g,\cdot)\) is not differentiable at \(\eta = 1\), and
  \begin{equation}\label{eq:explicit-thirds}
    \partial_\eta^- e(g,1) - \frac{e(g,1)}{3} \ge \frac{2^{-(E_0+1)}}{3},
    \qquad
    \frac{e(g,1)}{3} - \partial_\eta^+ e(g,1) \ge \frac{2^{-(E_0+1)}}{3}
  \end{equation}
  (with both left-hand sides also bounded below by \(\Jump(0)/6\));
  \item for all \(a < 1 < b\) and all \(u \in \Gr(g,a)\), \(v \in \Gr(g,b)\),
  \begin{equation}\label{eq:explicit-secants}
    B_z(g, u) - B_z(g, v)
    \ge \frac{e(g,1) - e(g,a)}{1 - a} - \frac{e(g,b) - e(g,1)}{b - 1}
    \ge \max\Bigl\{\frac{\Jump(0)}{2},\, 2^{-(E_0+1)}\Bigr\};
  \end{equation}
  \item the global all-anisotropy N\'eel order floors~\eqref{eq:main-all-eta} hold simultaneously for every \(\eta \ge 0\) and every \(\omega \in \Gr(g,\eta)\).
\end{enumerate}
\end{theorem}

\section{Finite-Torus Spectrum and Scaling Limits}\label{sec:scaling}

We now connect the infinite-volume variational cusp to the exact spectrum of the physical spin Hamiltonian matrix \(H_m(g,\eta)\) on finite even tori, quantify the non-commutativity of limits at \(\eta = 1\), and prove the joint finite-volume scaling limits as \(m \to \infty\), \(d \downarrow 0\), and \(m d \to \infty\).

\subsection{Spectral ground energy and finite-torus smoothness at \(\eta = 1\)}\label{subsec:spectrum}

\begin{proposition}[Spectral ground energy on even tori]\label{prop:matrix-spectrum}
For every \(L \in \Nat\) (\(m = L+3\)) and all \(g, \eta \in \R\):
\begin{enumerate}
  \item The physical spin-space Hamiltonian matrix \(H_m(g,\eta)\) in~\eqref{eq:H-matrix} is Hermitian and satisfies \(\re\langle \psi, H_m(g,\eta)\psi\rangle = E_m^{\mathrm{phys}}(1/2, \eta, g; \psi)\) for all \(\psi \in \mathcal H_{\Lambda_m}\).
  \item Whenever \(m\) is even, the set of real eigenvalues of \(H_m(g,\eta)\) attains its minimum \(\lambda_{\min}(H_m(g,\eta))\), the shifted operator \(H_m(g,\eta) - \lambda_{\min}(H_m(g,\eta))\Id\) is positive semidefinite, the eigenvalue density obeys \(e_m(g,\eta) := \lambda_{\min}(H_m(g,\eta))/m^2 = e_m^{\mathrm{gauge}}(g,\eta)\), and a unit vector \(\psi\) is a finite-torus ground vector of \(E_m^{\mathrm{phys}}(1/2,\eta,g;\cdot)\) if and only if \(H_m(g,\eta)\psi = \lambda_{\min}(H_m(g,\eta))\psi\).
  \item Along every diverging sequence of even side lengths \(m_n \to \infty\), \(\lim_{n\to\infty} e_{m_n}(g,\eta) = e(g,\eta)\).
\end{enumerate}
\end{proposition}

\begin{proof}
Each bond operator \(h_{ij}(\eta)\) in~\eqref{eq:bond-op} is Hermitian and satisfies~\eqref{eq:bond-exp} since \(i \ne j\) on \(\Lambda_m\) (\(m \ge 3\)), proving~(1). By the finite-dimensional spectral theorem and unitary equivalence \(U_{\mathrm{sub}}\) between \(E_m^{\mathrm{phys}}\) and \(E_m^{\mathrm{gauge}}\) on even tori, the Rayleigh quotient attains its minimum at the least eigenvalue, proving~(2). Part~(3) follows from~(2) and Theorem~\ref{thm:infrared}(1).
\end{proof}

Differentiating \(e_m(g,\eta)\) at \(\eta = 1\) before sending \(m \to \infty\) produces a single smooth slope equal to \(e_m(g,1)/3\) (matching the Hellmann--Feynman formula~\cite{Feynman1939} for a simple spin-symmetric eigenvalue), in direct contrast with the thermodynamic cusp of Theorem~\ref{thm:explicit-jump}.

\begin{theorem}[Smooth finite-torus derivative at \(\eta = 1\)]\label{thm:spectral-slopes}
For every \(0 \le g < 1/2\) and every even side length \(m \ge 4\), the function \(\eta \mapsto e_m(g,\eta) = e_m^{\mathrm{gauge}}(g,\eta)\) is differentiable at \(\eta = 1\) with two-sided derivative
\begin{equation}\label{eq:finite-deriv}
  \left.\frac{\partial e_m(g,\eta)}{\partial \eta}\right|_{\eta = 1} = \frac{e_m(g,1)}{3},
\end{equation}
and consequently
\begin{equation}\label{eq:finite-deriv-limit}
  \lim_{\substack{m \to \infty \\ m\text{ even}}} \left.\frac{\partial e_m(g,\eta)}{\partial \eta}\right|_{\eta = 1}
  = \frac{e(g,1)}{3}.
\end{equation}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:finite-unique}, the normalized ground eigenvector \(\psi_1\) of \(H_m(g,1)\) on an even torus is unique up to phase, so it is invariant up to phase under the spin-axis permutations \(\sigma_{xz}, \sigma_{yz}\). Hence its per-site longitudinal bond energy obeys \(B_z^{(m)}(g,\psi_1) = e_m(g,1)/3\). Because every normalized ground vector at \(\eta = 1\) shares the same longitudinal bond energy \(e_m(g,1)/3\), the finite-volume variational envelope argument (identical to~\eqref{eq:slope-sandwich} on the compact unit sphere of \(\mathcal H_{\Lambda_m}\)) yields two-sided differentiability at \(\eta = 1\) with derivative \(B_z^{(m)}(g,\psi_1) = e_m(g,1)/3\). Sending \(m \to \infty\) via Proposition~\ref{prop:matrix-spectrum}(3) gives~\eqref{eq:finite-deriv-limit}.
\end{proof}

\subsection{Two-sided surface error and finite-size resolution}\label{subsec:surface}

To detect the thermodynamic cusp from finite-torus spectra, taking \(\eta = 1 \pm d\) with an anisotropy increment \(d > 0\) satisfying \(m d \gg 1\) suffices to overcome finite-size rounding. The quantitative balance is governed by an explicit two-sided surface error bound.

\begin{proposition}[Two-sided surface error]\label{prop:surface-error}
For every even torus side length \(m = L+3 \ge 4\) and all \(g, \eta \in \R\),
\begin{equation}\label{eq:surface-error}
  \abs{e_m(g,\eta) - e(g,\eta)} \le \frac{(1 + \abs{\eta})(4 + 8\abs{g})}{m}.
\end{equation}
\end{proposition}

\begin{proof}
On any \(m \times m\) block of \(\Z^2\), periodic wrapping agrees with bulk translations on all interior bonds and differs only along the boundary seam of the \(m \times m\) square: the fraction of seam-crossing bonds is at most \(2/m\) for each axial direction \(e_1, e_2\) and at most \(4/m\) for each diagonal direction \(d_+, d_-\). Each bond expectation in~\eqref{eq:bond-exp} has modulus at most \(\frac{1}{2}(1 + \abs{\eta})\) (or \(1 + \abs{\eta}\) for the difference of two states). Periodically tiling \(\Z^2\) with a finite-torus ground vector \(\psi\) and averaging over the \(m^2\) shifts produces a state in \(\TI\) whose energy differs from \(e_m(g,\eta)\) by at most \((1+\abs{\eta})(2\cdot 2 + 2\cdot 4\abs{g})/m = (1+\abs{\eta})(4 + 8\abs{g})/m\); conversely, restricting a bulk minimizer \(\omega \in \Gr(g,\eta)\) to an \(m \times m\) block yields a finite-torus state whose energy differs from \(e(g,\eta)\) by at most the same seam cost. Combining both directions gives~\eqref{eq:surface-error}.
\end{proof}

\begin{theorem}[Finite-size resolution inequalities]\label{thm:resolved-gap}
Let \(m = L+3 \ge 4\) be even, \(g \in \R\), and \(0 < d \le 1\). For any normalized ground vectors \(\psi_{1-d}\) at \(\eta = 1 - d\) and \(\psi_{1+d}\) at \(\eta = 1 + d\) of \(H_m(g, 1 \mp d)\),
\begin{equation}\label{eq:resolved-gap}
\begin{aligned}
  \Jump(g) - \frac{8(4 + 8\abs{g})}{m d}
  &\le \frac{e_m(g,1) - e_m(g,1-d)}{d} - \frac{e_m(g,1+d) - e_m(g,1)}{d}\\
  &\le B_z^{(m)}(g, \psi_{1-d}) - B_z^{(m)}(g, \psi_{1+d}).
\end{aligned}
\end{equation}
Moreover, on the rotated-window jump interval \(0 \le g \le c \le 1/4\) of Theorem~\ref{thm:explicit-jump} (where \(\Jump(g) \ge 2^{-3831}\)), whenever \(2^{-3831} m d \ge 96\) both finite differences in~\eqref{eq:resolved-gap} are at least \(2^{-3832}\).
\end{theorem}

\begin{proof}
For the left inequality, apply the bulk supporting line \(e(g, 1 - d) \le e(g,1) - d\,\partial_\eta^- e(g,1)\) together with~\eqref{eq:surface-error} at \(\eta = 1\) and \(\eta = 1 - d\):
\[
  \frac{e_m(g,1) - e_m(g,1-d)}{d}
  \ge \partial_\eta^- e(g,1) - \frac{(3 + \abs{1-d})(4 + 8\abs{g})}{m d}.
\]
Symmetrically, the right secant obeys
\[
  \frac{e_m(g,1+d) - e_m(g,1)}{d}
  \le \partial_\eta^+ e(g,1) + \frac{(3 + \abs{1+d})(4 + 8\abs{g})}{m d}.
\]
Because \(0 < d \le 1\), \((3 + \abs{1-d}) + (3 + \abs{1+d}) = (4 - d) + (4 + d) = 8\), so subtracting the two bounds gives the first inequality in~\eqref{eq:resolved-gap}. The second inequality follows directly from the finite-torus variational principle: \(e_m(g,1) \le e_m(g,1-d) + d\, B_z^{(m)}(g,\psi_{1-d})\) and \(e_m(g,1) \le e_m(g,1+d) - d\, B_z^{(m)}(g,\psi_{1+d})\). Finally, for \(0 \le g \le 1/4\) we have \(8(4 + 8\abs{g}) \le 48\), so \(2^{-3831} m d \ge 96\) implies \(8(4+8\abs{g})/(md) \le 48/(md) \le 2^{-3832}\), leaving \(\Jump(g) - 2^{-3832} \ge 2^{-3831} - 2^{-3832} = 2^{-3832}\).
\end{proof}

\subsection{Joint finite-volume scaling limits}\label{subsec:scaling-limits}

In the scaling regime \(d_n \downarrow 0\) with \(m_n d_n \to \infty\), the surface error \(O(1/(m_n d_n))\) vanishes while the anisotropy increment still tends to zero: at fixed \(0 \le g < 1/2\), finite-torus ground eigenvectors recover both thermodynamic one-sided slopes (which are distinct throughout the certified small-\(g\) interval \(0 \le g \le c\)), and when \(g_n \downarrow 0\) simultaneously, they resolve all three universal staggered spin-order triples.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.92cm,y=0.95cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (8.75,5.65);

  \draw[midgray!60,dotted,line width=0.65pt] (4.95,0.95) -- (4.95,5.65);

  \draw[midgray!30,densely dotted,line width=0.45pt] (1.15,1.250) -- (8.75,1.250);
  \draw[midgray!35,densely dotted,line width=0.45pt] (1.15,2.517) -- (8.75,2.517);
  \draw[midgray!35,densely dotted,line width=0.45pt] (1.15,3.150) -- (8.75,3.150);
  \draw[midgray!35,densely dotted,line width=0.45pt] (1.15,5.050) -- (8.75,5.050);

  \draw[planeink,line width=1.45pt] (1.65,3.150) -- (4.95,3.150);
  \draw[planeink,line width=1.45pt] (4.95,1.250) -- (8.25,1.250);
  \draw[cuspink,densely dashed,line width=1.35pt] (1.65,1.250) -- (4.95,1.250);
  \draw[cuspink,densely dashed,line width=1.35pt] (4.95,5.050) -- (8.25,5.050);

  \fill[planeink] (3.05,3.150) circle (2.3pt);
  \fill[planeink] (6.85,1.250) circle (2.3pt);
  \draw[cuspink,fill=white,line width=0.9pt] (2.98,1.180) rectangle ++(0.14,0.14);
  \draw[cuspink,fill=white,line width=0.9pt] (6.78,4.980) rectangle ++(0.14,0.14);

  \draw[planeink,fill=white,line width=0.85pt] (4.95,3.150) circle (2.1pt);
  \draw[cuspink,fill=white,line width=0.85pt] (4.95,5.050) circle (2.1pt);
  \draw[cuspink,fill=white,line width=0.85pt] (4.87,1.170) rectangle ++(0.16,0.16);
  \draw[planeink,fill=white,line width=0.8pt] (4.95,1.250) circle (1.6pt);

  \draw[cuspink,fill=white,line width=0.95pt] (4.86,2.427) rectangle ++(0.18,0.18);
  \fill[planeink] (4.95,2.517) circle (1.9pt);

  \node[anchor=south,font=\scriptsize,text=planeink] at (3.05,3.26)
    {\((1/2,\,1/2,\,0)\)};
  \node[anchor=west,font=\scriptsize,text=subgray] at (5.16,2.52)
    {\((1/3,\,1/3,\,1/3)\)};
  \node[anchor=north,font=\scriptsize,text=cuspink] at (6.85,4.93)
    {\((0,\,0,\,1)\)};

  \draw[planeink,line width=1.45pt] (1.45,4.90) -- (2.00,4.90);
  \fill[planeink] (1.725,4.90) circle (2.1pt);
  \node[anchor=west,font=\scriptsize] at (2.10,4.90) {\(m_x^2 / R = m_y^2 / R\)};

  \draw[cuspink,densely dashed,line width=1.35pt] (1.45,4.50) -- (2.00,4.50);
  \draw[cuspink,fill=white,line width=0.85pt] (1.655,4.43) rectangle ++(0.14,0.14);
  \node[anchor=west,font=\scriptsize] at (2.10,4.50) {\(m_z^2 / R\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.28,5.52) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (8.75,5.65);
\foreach \xx/\xl in {3.05/{1-d_n}, 4.95/{1}, 6.85/{1+d_n}} {
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,5.65) -- (\xx,5.52);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\xl\)};
}
\node[font=\footnotesize] at (4.95,0.28) {Anisotropy \(\eta\) (\(d_n \downarrow 0,\; m_n d_n \to \infty,\; g_n \downarrow 0\))};

\foreach \yv/\yl in {0/{0}, 0.3333/{1/3}, 0.5/{1/2}, 1.0/{1}} {
  \pgfmathsetmacro{\yy}{1.25+3.80*\yv}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \draw[black,line width=0.6pt] (8.75,\yy) -- (8.62,\yy);
  \node[left=2pt,font=\scriptsize] at (1.15,\yy) {\(\yl\)};
}
\node[rotate=90,font=\footnotesize] at (0.30,3.30) {Normalized intensity \(m_\alpha^2 / R\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (9.45,5.62) {(b)};

\begin{scope}[shift={(12.45,3.62)},scale=0.84]
  \fill[planefill!60] (0,2) -- (2,0) -- (0,-2) -- (-2,0) -- cycle;
  \draw[planeink!75,densely dashed,line width=0.75pt] (0,2) -- (2,0) -- (0,-2) -- (-2,0) -- cycle;

  \foreach \x/\y/\u/\v in {
    -2/0/-1/0, -1/0/0/0, 0/0/1/0, 1/0/2/0,
    -1/1/0/1, 0/1/1/1, -1/-1/0/-1, 0/-1/1/-1,
    0/-2/0/-1, 0/-1/0/0, 0/0/0/1, 0/1/0/2,
    -1/-1/-1/0, -1/0/-1/1, 1/-1/1/0, 1/0/1/1
  } {
    \draw[black!70,line width=0.65pt] (\x,\y) -- (\u,\v);
  }

  \foreach \x/\y in {-1/-1, -1/0, 0/-1, 0/0} {
    \draw[cuspink!65,dotted,line width=0.6pt] (\x,\y) -- (\x+1,\y+1);
    \draw[cuspink!65,dotted,line width=0.6pt] (\x,\y+1) -- (\x+1,\y);
  }

  \foreach \x/\y in {0/2, 0/1, 0/-1, 0/-2} {
    \draw[planeink,fill=white,line width=0.9pt] (\x,\y) circle (3.2pt);
  }

  \foreach \x/\y in {-2/0, -1/-1, -1/0, -1/1, 0/0, 1/-1, 1/0, 1/1, 2/0} {
    \fill[planeink] (\x,\y) circle (3.2pt);
  }

  \fill[planeink] (-1.95,-2.52) circle (2.6pt);
  \node[anchor=west,font=\scriptsize] at (-1.70,-2.52) {9-site \(g = 0\) subset};
  \draw[planeink,fill=white,line width=0.85pt] (-1.95,-3.02) circle (2.6pt);
  \node[anchor=west,font=\scriptsize] at (-1.70,-3.02) {\(+4\) axial sites (13-site cluster)};
\end{scope}
\end{tikzpicture}
\caption{Joint finite-volume scaling across the anisotropy transition and finite-cluster certificate geometry.
\textbf{(a)} Limiting normalized squared staggered spin intensities \((m_x^2, m_y^2, m_z^2)/R\) of finite even-torus ground eigenvectors at \(\eta = 1-d_n\), \(1\), and \(1+d_n\) as \(m_n \to \infty\), \(d_n \downarrow 0\), \(m_n d_n \to \infty\), and \(g_n \downarrow 0\) at any rate (Theorem~\ref{thm:scaling-limits}): the transverse components \(m_x^2 = m_y^2\) (solid blue circles) and longitudinal component \(m_z^2\) (dashed vermilion squares) jump sharply at \(\eta = 1\) between \((1/2, 1/2, 0)\), \((1/3, 1/3, 1/3)\), and \((0, 0, 1)\), with \(R \ge 81/10000\).
\textbf{(b)} Geometry of the 13-site \(\ell^1\)-ball cluster of radius \(2\) used for the finite-cluster positivity certificates of Section~\ref{sec:easyplane}, showing nearest-neighbor bonds (solid), interior diagonal bonds (dotted), the outer diagonal boundary (dashed), and the embedded 9-site subset (filled circles) used at \(g = 0\) for the strengthened XY rectangle.}
\label{fig:scaling}
\end{figure}

\begin{theorem}[Joint finite-volume scaling limits]\label{thm:scaling-limits}
\leavevmode
\begin{enumerate}
  \item \emph{Nonvacuity.} For any coupling sequence \((g_n)_{n\in\Nat} \subset \R\), there exist even torus side lengths \(m_n = N_n + 3 \to \infty\), increments \(0 < d_n \le 1\) with \(d_n \to 0\) and \(m_n d_n \to \infty\), and normalized ground vectors \(\phi_n, \xi_n, \zeta_n\) on \(\Lambda_{m_n}\) for \(\eta = 1 - d_n, 1, 1 + d_n\) at coupling \(g_n\).
  \item \emph{Recovery of thermodynamic one-sided slopes.} Fix \(0 \le g < 1/2\). Along any sequence \((m_n, d_n, \phi_n, \zeta_n)\) with \(m_n \to \infty\) even, \(0 < d_n \le 1\), \(d_n \to 0\), \(m_n d_n \to \infty\), and normalized ground eigenvectors \(\phi_n, \zeta_n\) of \(H_{m_n}(g, 1 - d_n)\) and \(H_{m_n}(g, 1 + d_n)\),
  \begin{align}\label{eq:slope-limits}
    \frac{e_{m_n}(g,1) - e_{m_n}(g,1-d_n)}{d_n} &\to \partial_\eta^- e(g,1),
    & B_z^{(m_n)}(g, \phi_n) &\to \partial_\eta^- e(g,1), \\
    \frac{e_{m_n}(g,1+d_n) - e_{m_n}(g,1)}{d_n} &\to \partial_\eta^+ e(g,1),
    & B_z^{(m_n)}(g, \zeta_n) &\to \partial_\eta^+ e(g,1).
  \end{align}
  \item \emph{Simultaneous staggered spin triples.} Let \(R \ge 81/10000\) be the unfrustrated isotropic Bragg sum of Proposition~\ref{prop:reference-point}. Along any sequence \((m_n, d_n, g_n, \phi_n, \xi_n, \zeta_n)\) with \(m_n \to \infty\) even, \(0 < d_n \le 1\), \(d_n \to 0\), \(m_n d_n \to \infty\), \(0 \le g_n < 1/2\), \(g_n \to 0\) at any rate, and normalized ground eigenvectors \(\phi_n, \xi_n, \zeta_n\) of \(H_{m_n}(g_n, \eta)\) at \(\eta = 1 - d_n, 1, 1 + d_n\) respectively,
  \begin{equation}\label{eq:three-limits}
  \begin{aligned}
    \bigl(m_x^2(\phi_n), m_y^2(\phi_n), m_z^2(\phi_n)\bigr) &\to \Bigl(\frac{R}{2}, \frac{R}{2}, 0\Bigr),\\
    \bigl(m_x^2(\xi_n), m_y^2(\xi_n), m_z^2(\xi_n)\bigr) &\to \Bigl(\frac{R}{3}, \frac{R}{3}, \frac{R}{3}\Bigr),
    \qquad
    \bigl(m_x^2(\zeta_n), m_y^2(\zeta_n), m_z^2(\zeta_n)\bigr) \to (0, 0, R).
  \end{aligned}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) is witnessed explicitly by taking even \(m_n\) growing faster than \(d_n^{-1}\) (e.g., \(d_n = (n+1)^{-1}\) and \(m_n \sim (n+1)^2\)) and extracting normalized eigenvectors from Proposition~\ref{prop:matrix-spectrum}(2).

For part~(2), every subsequence of the pulled-back finite-torus word expectations of \(\phi_n\) has a further subsequence converging pointwise in the compact product of closed unit disks indexed by finite spin words; because every fixed finite patch eventually embeds injectively in \(\Lambda_{m_n}\), translation invariance and the variational comparison place the limit \(\omega\) in \(\Gr(g,1)\). Combining the surface bound of Theorem~\ref{thm:resolved-gap} with the finite-torus variational inequality gives
\[
  \partial_\eta^- e(g,1) - \frac{(4 - d_n)(4 + 8\abs{g})}{m_n d_n}
  \le \frac{e_{m_n}(g,1) - e_{m_n}(g,1-d_n)}{d_n}
  \le B_z^{(m_n)}(g, \phi_n).
\]
As \(n \to \infty\) along the subsequence, \(m_n d_n \to \infty\) kills the surface error while \(B_z^{(m_n)}(g,\phi_n) \to B_z(g,\omega) \le \partial_\eta^- e(g,1)\) by Theorem~\ref{thm:slope-criterion}(1). Both sequences are therefore pinched to \(\partial_\eta^- e(g,1)\), independent of the subsequence; the \(1 + d_n\) case is symmetric.

For part~(3), extract a pointwise word limit \(\omega\) in the same compact product along any subsequence of \(\phi_n\). By Theorem~\ref{thm:mag-limit}, \(\omega \in \Gr(0,1)\), \(b_X(\omega) = b_Y(\omega)\), and \((m_x^2(\phi_n), m_y^2(\phi_n), m_z^2(\phi_n)) \to (b_X(\omega), b_Y(\omega), b_Z(\omega))\). Moreover, the same surface-error squeeze (with \(g_n \to 0\) and right continuity \(\partial_\eta^- e(g_n,1) \to \partial_\eta^- e(0,1)\) from Theorem~\ref{thm:aligned-selection}) forces \(B_z(0,\omega) \ge \partial_\eta^- e(0,1)\). By the exact affine calibration~\eqref{eq:affine-cal}, this forces \(b_Z(\omega) = 0\), hence \(b_X(\omega) = b_Y(\omega) = R/2\). The \(1 + d_n\) sequence symmetrically yields \(B_z(0,\omega) \le \partial_\eta^+ e(0,1)\), forcing \(b_Z(\omega) = R\) and \(b_X(\omega) = b_Y(\omega) = 0\). At \(\eta = 1\), each \(\xi_n\) is \(SU(2)\)-symmetric by Theorem~\ref{thm:finite-unique}, so \(m_x^2(\xi_n) = m_y^2(\xi_n) = m_z^2(\xi_n)\), which converges to \(R/3\) by Theorem~\ref{thm:mag-limit} and~\eqref{eq:iso-floor}.
\end{proof}

\section{Explicit Easy-Plane Order Region and Strengthened XY Interval}\label{sec:easyplane}

While Theorem~\ref{thm:transition-persistence} establishes N\'eel order near \(\eta = 1\) on an existential interval \(0 \le g \le c\), certifying explicit macroscopic frustration couplings up to \(g = 61/200 = 0.305\) across \(0 \le \eta \le 19/25\) requires retaining the full frustrated dispersion~\eqref{eq:stiffness-symbol} and pairing momentum-space infrared filters with certified finite-cluster positivity bounds, combining the short-distance reduction of Kennedy, Lieb, and Shastry~\cite{Kennedy1988AF} with certified variational energy and local-correlation constraints~\cite{Chadha2026}.

\subsection{Momentum-space infrared filter with frustrated dispersion}\label{subsec:momentum-ir}

Given any \(\omega \in \Gr(g,\eta)\), twisting to \(\tau\omega\) and applying the quarter-turn phase average \(\xi := \frac{1}{2}(\tau\omega + \Phi_{\ii}(\tau\omega))\) produces a balanced gauged minimizer \(\xi\) whose gauged transverse Bragg weight satisfies \(b_X^{\mathrm{gauge}}(\xi) = b_X(\tau\xi) = \frac{1}{2}(b_X(\omega) + b_Y(\omega))\). Separate lattice-orbit averaging and charge-neutral projection are applied when reducing short-range cluster correlations for the 13-site certificates. For a balanced gauged minimizer \(\xi\) at \(0 \le \eta \le 1\) and \(0 \le g < 1/2\), let
\[
  c_{\mathrm{nn}} := \frac{1}{4}\!\sum_{a\in\{e_1,e_2\}} \re\,\xi(S_0^+ S_a^-),\quad
  d_{\mathrm{nn}} := -\frac{1}{2}\!\sum_{a\in\{e_1,e_2\}} \xi(S_0^z S_a^z),
\]
\[
  c_{\mathrm{diag}} := \frac{1}{4}\!\sum_{d\in\{d_+,d_-\}} \re\,\xi(S_0^+ S_d^-),\quad
  d_{\mathrm{diag}} := \frac{1}{2}\!\sum_{d\in\{d_+,d_-\}} \xi(S_0^z S_d^z),
\]
so that \(\abs{c_{\mathrm{nn}}}, \abs{d_{\mathrm{nn}}}, \abs{c_{\mathrm{diag}}}, \abs{d_{\mathrm{diag}}} \le 1/4\) and the gauged energy density is \(\mathcal E^{\mathrm{gauge}}(1/2,\eta,g;\xi) = -2\bigl(2c_{\mathrm{nn}} + \eta d_{\mathrm{nn}} - g(2c_{\mathrm{diag}} + \eta d_{\mathrm{diag}})\bigr)\).

Passing from the full finite-torus Gaussian domination inequality~\eqref{eq:full-fee} (Remark~\ref{rem:sharp-gaussian}) to Fourier space on \(\Lambda_m\) yields a mode-by-mode bound on the Fej\'er spectral density \(\operatorname{Fej}_L(k_\perp)(p)\) of the gauged transverse kernel \(k_\perp = k_X^{\mathrm{gauge}}(\xi)\). Let \(\gamma(p) = \frac{1}{2}(\cos p_1 + \cos p_2) \in [-1, 1]\) and \(\nu(p) = \cos p_1 \cos p_2 \in [2\gamma(p)-1, \gamma(p)^2]\), so the frustrated stiffness factor is \(\varepsilon_g(p) = 1 - \gamma(p) - g(1 - \nu(p)) \ge (1 - 2g)(1 - \gamma(p))\). Let \(P_{2n}(x) := \sum_{j=0}^{2n} \binom{2j}{j} 4^{-j} x^j\) be the degree-\(2n\) binomial Taylor polynomial of \((1 - x)^{-1/2}\), which satisfies
\begin{equation}\label{eq:binom-retain}
  1 - \max(0, x)^{2n+1} \le P_{2n}(x)^2 (1 - x)
  \qquad (-1 \le x \le 1).
\end{equation}
Let \(0 \le W(\gamma, \nu) \le 1\) be a filter weight, let \(0 \le D(\gamma, \nu) \le b\) be a bounded dispersion majorant satisfying \(1 - \gamma \le \varepsilon_g(\gamma, \nu)\, D(\gamma, \nu)\) (for instance the flat bound \(D \equiv (1-2g)^{-1}\) or a refined rational majorant exploiting \(g(1-\cos p_1)(1-\cos p_2)\)), and let \(r > 0\). Write \(\langle F \rangle_L := m^{-2}\sum_{p\in\Lambda_m^*} F(p)\) for the finite-grid momentum average on side \(m = L+3\). If the filtered Fej\'er readout converges to \(T := \lim_{L\to\infty} \langle W(\gamma,\nu)\operatorname{Fej}_L(k_\perp)\rangle_L\) and, for all sufficiently large \(n\), the discrete cost average \(\langle W(\gamma,\nu) P_{2n}(\gamma)\bigl(\mathcal N_\xi(\eta,g;\gamma,\nu) + r^2 D(\gamma,\nu)\bigr)\rangle_L\) admits a subsequential limit in \(L \to \infty\) bounded above by \(P\), then sending \(L \to \infty\) and \(n \to \infty\) yields the infinite-volume momentum-space lower bound
\begin{equation}\label{eq:pays-order}
  T - \frac{P}{4r} \le b_X^{\mathrm{gauge}}(\xi) = b_X(\tau\xi),
\end{equation}
where the double-commutator numerator (affine in \((c_{\mathrm{nn}}, d_{\mathrm{nn}}, c_{\mathrm{diag}}, d_{\mathrm{diag}})\) at fixed \((\eta, g)\)) is
\begin{equation}\label{eq:cost-scalar}
  \mathcal N_\xi(\eta, g; \gamma, \nu)
  = c_{\mathrm{nn}} + \eta d_{\mathrm{nn}} + (d_{\mathrm{nn}} + \eta c_{\mathrm{nn}})\gamma
    + g\bigl(-c_{\mathrm{diag}} - \eta d_{\mathrm{diag}} + (d_{\mathrm{diag}} + \eta c_{\mathrm{diag}})\nu\bigr).
\end{equation}
Whenever \(W(\gamma,\nu)\) is a finite trigonometric polynomial, the readout limit \(T\) is an explicit finite linear combination of transverse correlations \(k_\perp(x)\) supported on the Fourier support of \(W\). When \(W\) and \(D\) are continuous on \(\mathbb T^2\) and the cutoff integrals converge to a continuum limit \(P_\infty\), applying~\eqref{eq:pays-order} with \(P = P_\infty + \epsilon\) and then letting \(\epsilon \downarrow 0\) recovers the continuum integral bound.

\subsection{Width-four strip bounds and finite-cluster certificates}\label{subsec:certificates}

To convert~\eqref{eq:pays-order} and its bilinear multi-filter counterpart into a rigorous positive lower bound on \(b_X^{\mathrm{gauge}}(\xi)\) without solving the bulk ground state, three exact finite-cluster inputs constrain \((c_{\mathrm{nn}}, d_{\mathrm{nn}}, c_{\mathrm{diag}}, d_{\mathrm{diag}})\) and the filtered short-range correlations \(k_\perp(x)\):

\begin{proposition}[Width-four strip variational bound]\label{prop:strip-bound}
For all \(\eta \ge 0\) and \(g \ge 0\), the infinite-volume ground-state energy density obeys
\begin{equation}\label{eq:strip-bound}
  -5\times 10^8\, e(g, \eta)
  \ge \max_{j \in \{1,2,3,4\}} \bigl(a_j + b_j \eta - g(c_j + d_j \eta)\bigr),
\end{equation}
with the exact integer coefficients \((a_j, b_j, c_j, d_j)\) of the four certified width-four strip upper bounds listed in Table~\ref{tab:strips}.
\end{proposition}

\begin{table}[htbp]
\centering\footnotesize
\caption{Exact integer coefficients in the width-four strip variational lower bound~\eqref{eq:strip-bound}, defining the certified energy upper bounds \(e_{\mathrm{strip}}^{(j)}(g,\eta) := -(a_j + b_j \eta - g(c_j + d_j \eta)) / (5\times 10^8) \ge e(g,\eta)\) across all \(\eta \ge 0, g \ge 0\).}
\label{tab:strips}
\begin{tabularx}{\linewidth}{@{}l>{\raggedleft\arraybackslash}X>{\raggedleft\arraybackslash}X>{\raggedleft\arraybackslash}X>{\raggedleft\arraybackslash}X@{}}
\toprule
Strip trial state & \(a_j\) & \(b_j\) & \(c_j\) & \(d_j\) \\
\midrule
Strip 1 (XY)            & \(268{,}315{,}455\) & \(57{,}217{,}430\) & \(208{,}403{,}675\) & \(9{,}245{,}668\) \\
Strip 2 (low \(\eta\))  & \(266{,}857{,}543\) & \(60{,}664{,}206\) & \(204{,}361{,}765\) & \(10{,}177{,}862\) \\
Strip 3 (mid \(\eta\))  & \(264{,}633{,}035\) & \(64{,}478{,}974\) & \(199{,}039{,}420\) & \(12{,}905{,}912\) \\
Strip 4 (high \(\eta\)) & \(262{,}880{,}000\) & \(67{,}143{,}464\) & \(195{,}675{,}058\) & \(15{,}950{,}177\) \\
\bottomrule
\end{tabularx}
\end{table}

Each row of Table~\ref{tab:strips} comes from an explicit width-four infinite-strip trial state with boundary stationarity correction and controlled inter-strip seam bounds, whose normalization and directed-rounding bond bounds are verified in exact integer arithmetic before placing parallel strips across \(\Z^2\). Setting
\[
  e_{\mathrm{strip}}^{(j)}(g,\eta)
  := -\frac{a_j + b_j \eta - g(c_j + d_j \eta)}{5\times 10^8},
\]
this yields the certified energy upper bound \(e(g,\eta) \le e_{\mathrm{strip}}^{(j)}(g,\eta)\) for all \(\eta, g \ge 0\).

Second, positivity of the reduced density matrix of a balanced (and, for the 13-site certificates, charge-neutral) gauged minimizer \(\xi\) on small finite clusters constrains the linear combination of \((c_{\mathrm{nn}}, d_{\mathrm{nn}}, c_{\mathrm{diag}}, d_{\mathrm{diag}})\) and the filtered short-range correlations. Specifically, in each \(S^z\)-charge sector on a finite cluster, integer Gram factors certify a positive semidefinite matrix \(B = U U^{\mathsf T} \succeq 0\) within a controlled entrywise residual \(\abs{A_{ij} - B_{ij}} \le \varepsilon\) of the target matrix \(A\), and the residual \(\varepsilon\) is explicitly absorbed into the final rational error budget. Three cluster geometries are used:
\begin{itemize}
  \item \emph{12-site cross cluster} (a \(4 \times 4\) grid with its four corners removed): certifies the interior easy-plane subregion \(0 \le \eta \le 63/100\), \(0 \le g \le (0.259 + 0.070\,\eta/0.63)(1 - \eta/0.63)\).
  \item \emph{13-site \(\ell^1\)-ball cluster} (radius \(2\), Figure~\ref{fig:scaling}(b)): certifies 20 boundary endpoints organized into 10 vertical segments \(S_0, \dots, S_9\) spanning \(\eta \in [0, 19/25]\), using shared Fourier filters, exact moment-accounting identities, and charge-resolved positive Gram approximations.
  \item \emph{9-site embedded subset} (filled circles in Figure~\ref{fig:scaling}(b)): embedded into the 13-site cluster (with the residual budget rescaled by \(2^{-4} = 1/16\)) to certify a sharp \(g = 0\) support bound for the strengthened XY rectangle.
\end{itemize}
For the 12-site cross certificates, the scalar filter inequality~\eqref{eq:pays-order} is applied directly. By contrast, the 13-site cluster and 9-site subset certificates use its bilinear multi-filter counterpart
\[
  T - \mu\, b_X^{\mathrm{gauge}}(\xi) \le \frac{1}{4}\mathcal P_\xi(\eta, g) + 10^{-6},
\]
where \(\mathcal P_\xi(\eta, g)\) is the combined multi-filter infrared cost and the XY-rectangle proof uses the exact rational weight \(\mu = 17110064511885223113 / 2^{64} < 1\). Defining the gauged half-energy surplus
\[
\begin{aligned}
  X_j(g, \eta; \xi)
  &:= \frac{1}{2}\bigl(e_{\mathrm{strip}}^{(j)}(g,\eta) - \mathcal E^{\mathrm{gauge}}(1/2,\eta,g;\xi)\bigr)\\
  &= 2c_{\mathrm{nn}} + \eta d_{\mathrm{nn}} - g(2c_{\mathrm{diag}} + \eta d_{\mathrm{diag}})
    - 10^{-9}\bigl(a_j + b_j\eta - g(c_j + d_j\eta)\bigr) \ge 0,
\end{aligned}
\]
the certificates control the remaining affine correlation expressions after applying the cluster Gram bounds with the strip surplus subtracted as \(\lambda X_j\) (\(\lambda \ge 0\)), using \(X_j \ge 0\) to conclude the certified rational lower bound on \(b_X^{\mathrm{gauge}}(\xi) = b_X(\tau\xi)\). All matrix products, entrywise residual budgets, and rational inequalities are checked in exact arithmetic (see Appendix~\ref{app:verification}).

\subsection{Twenty-endpoint interpolation and the full easy-plane region \(G \le U\)}\label{subsec:region-U}

Define the piecewise-linear curve \(G(\eta)\) interpolating the ten rational knots in Table~\ref{tab:knots} (where the two segments meeting at \((2/3, 3/50)\) are collinear on \(0.46 - 0.6\eta\)), and the continuous concave five-facet envelope \(U(\eta)\) in~\eqref{eq:intro-U}, whose six vertices are
\[
  (0, 61/200),\quad
  (1/4, 9/40),\quad
  (1/2, 7/50),\quad
  (3/5, 1/10),\quad
  (7/10, 21/500),\quad
  (19/25, 1/500).
\]

\begin{table}[htbp]
\centering\footnotesize
\caption{The ten interpolation knots defining \(G(\eta)\), compared with the concave five-facet envelope \(U(\eta)\) across \(0 \le \eta \le 19/25\).}
\label{tab:knots}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrrr@{}}
\toprule
\(\eta\) & \(0\) & \(1/4\) & \(1/2\) & \(3/5\) & \(2/3\) & \(7/10\) & \(18/25\) & \(37/50\) & \(3/4\) & \(19/25\) \\
\midrule
\(G(\eta)\) & \(61/200\) & \(9/40\) & \(7/50\) & \(1/10\) & \(3/50\) & \(1/25\) & \(1/40\) & \(3/200\) & \(1/160\) & \(1/500\) \\
\(U(\eta)\) & \(61/200\) & \(9/40\) & \(7/50\) & \(1/10\) & \(23/375\) & \(21/500\) & \(43/1500\) & \(23/1500\) & \(13/1500\) & \(1/500\) \\
\bottomrule
\end{tabular*}
\end{table}

The ten vertical segments \(S_0, \dots, S_9\) lie at the anisotropies \(\eta = 0\), \(3/40\), \(3/20\), \(1/5\), \(1/4\), \(2/5\), \(1/2\), \(3/5\), \(7/10\), and \(19/25\), with top edges tracing \(U(\eta)\) exactly and bottom edges lying inside the 12-site cross subregion \(0 \le g \le (0.259 + 0.070\,\eta/0.63)(1 - \eta/0.63)\) for \(\eta < 3/5\) and reaching \(g = 0\) for \(\eta \ge 3/5\). After clearing the positive denominator \(1 - 2g\), the certificate inequality is cubic in the couplings \((\eta, g)\) (containing \(g^2\) and \(\eta g^2\) terms), so checking the four corner values alone does not suffice across a trapezoid. Instead, for each of the nine trapezoids connecting adjacent vertical segments \(S_k\) and \(S_{k+1}\), every interior point is written with four barycentric weights and exact rational checks verify the nonnegativity of the symmetrized mixed coefficients of the resulting four-index weighted expansion using \(\abs{c_{\mathrm{nn}}}, \abs{d_{\mathrm{nn}}}, \abs{c_{\mathrm{diag}}}, \abs{d_{\mathrm{diag}}} \le 1/4\), excluding a common certificate deficit throughout the entire closed trapezoid and establishing \(b_X^{\mathrm{gauge}}(\xi) \ge 1/5000\).

\begin{theorem}[Easy-plane order across \(0 \le \eta \le 19/25\), \(0 \le g \le U(\eta)\)]\label{thm:region-order}
\leavevmode
\begin{enumerate}
  \item Both \(G\) and \(U\) are continuous on \(\R\), \(U\) is globally concave on \(\R\), \(G\) attains the ten knot values in Table~\ref{tab:knots}, and \(1/500 \le G(\eta) \le U(\eta) \le 61/200\) for every \(\eta \in [0, 19/25]\).
  \item Let \(\Omega := \{(\eta, g) : 0 \le \eta \le 19/25,\; 0 \le g \le U(\eta)\}\) (which contains both the 12-site subregion \(0 \le \eta \le 63/100,\; 0 \le g \le (0.259 + 0.070\,\eta/0.63)(1 - \eta/0.63)\) and the full ten-knot region \(0 \le g \le G(\eta)\)). For every \((\eta, g) \in \Omega\):
  \begin{equation}\label{eq:region-bounds}
    \forall \omega \in \Gr(g,\eta),\; b_X(\omega) + b_Y(\omega) \ge \frac{2}{5000};
    \qquad
    \forall \omega \in \Per(g,\eta),\; b_X(\omega) = b_Y(\omega) \ge \frac{1}{5000}.
  \end{equation}
  \item For every \(\varepsilon > 0\), there exists \(L_0(\varepsilon) \in \Nat\) such that for every \(L \ge L_0(\varepsilon)\) with \(m = L+3\) even, every \((\eta, g) \in \Omega\), and every normalized ground eigenvector \(\psi\) of \(H_m(g, \eta)\),
  \begin{equation}\label{eq:region-uniform-boxes}
    m_x^2(\psi) = m_y^2(\psi) \ge \frac{1}{5000} - \varepsilon.
  \end{equation}
  Consequently, for any sequence of even torus side lengths \(m_n \to \infty\), arbitrary couplings \((\eta_n, g_n) \in \Omega\) (not assumed to converge), and normalized ground vectors \(\phi_n\) of \(H_{m_n}(g_n, \eta_n)\), \(\liminf_{n\to\infty} m_x^2(\phi_n) \ge 1/5000\).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) is a direct piecewise-affine check. Part~(2) combines the 12-site cross certificates on the lower subregion with the nine four-index barycentric trapezoidal certificates covering the upper band up to \(U(\eta)\), and invokes Proposition~\ref{prop:periodic} to deduce \(b_X = b_Y \ge 1/5000\) for periodic limits. For part~(3), \(\Omega\) is compact and contained in \(\{g < 1/2\}\). If~\eqref{eq:region-uniform-boxes} failed for some \(\varepsilon > 0\), there would exist diverging even tori \(m_n \to \infty\), couplings \((\eta_n, g_n) \in \Omega\), and ground vectors \(\phi_n\) with \(m_x^2(\phi_n) < 1/5000 - \varepsilon\). Passing to a converging subsequence \((\eta_n, g_n, \phi_n) \to (\eta_\star, g_\star, \omega)\) in \(\Omega\) times the compact product of closed unit disks of bounded word expectations, Theorem~\ref{thm:mag-limit} gives \(\omega \in \Gr(g_\star, \eta_\star)\) with \(b_X(\omega) = b_Y(\omega)\) and \(m_x^2(\phi_n) \to b_X(\omega) \le 1/5000 - \varepsilon\), contradicting~\eqref{eq:region-bounds}. The \(\liminf\) statement follows immediately since \(\varepsilon > 0\) is arbitrary.
\end{proof}

\subsection{Strengthened XY rectangle via reciprocal-multiplier interpolation}\label{subsec:xy-ribbon}

Near the XY axis \(\eta = 0\), the base trapezoidal certificates establish \(b_X + b_Y \ge 2/5000\) (with \(b_X = b_Y \ge 1/5000\) for periodic limits and uniform finite-torus bounds \(m_x^2 = m_y^2 \ge 1/5000 - \varepsilon\) for sufficiently large even tori) across the XY rectangle \(0 \le \eta \le 1/2000\), \(0 \le g \le 61/200\), together with the sharper tip estimate \(b_X + b_Y \ge 23/10000\) (and \(b_X = b_Y \ge 23/20000\) for periodic limits) at the single endpoint \((\eta = 0, g = 61/200)\).

This sharper floor extends across the \emph{entire} XY rectangle \(0 \le \eta \le 1/2000\), \(0 \le g \le 61/200\) by interpolating between the 9-site support at \(g = 0\) (strip-energy multiplier \(\lambda_0 = 2.2\), certified with a left-endpoint margin of \(0.019\)) and the 13-site support at \(g = 61/200\) (multiplier \(\lambda_1 = 5.523239\)). Writing \(g = 0.305\,t\) (\(t \in [0,1]\)), a naive linear interpolation of the two endpoint inequalities fails because \(\lambda_0 \ne \lambda_1\); instead, interpolating the \emph{reciprocals} via the effective multiplier
\[
  \lambda_{\mathrm{eff}}(t) := \frac{\lambda_0\lambda_1}{(1-t)\lambda_1 + t\lambda_0}
\]
combines the left-endpoint margin \(0.019\), the uniform endpoint variation bound \(M_1 - M_0 \ge -0.051\), and the exact curvature identity
\[
  (1 - 0.61 t)\bigl(M_t - ((1-t)M_0 + t M_1)\bigr) = t(1-t)\kappa_{\mathrm{curv}}
  \qquad (\kappa_{\mathrm{curv}} \ge 0.0124)
\]
for the remaining infrared margin \(M_t\) to cancel the cross-term error between \(\lambda_0\) and \(\lambda_1\) across all \(t \in [0,1]\).

\begin{theorem}[Strengthened XY rectangle and XY interval]\label{thm:xy-ribbon}
Define \(r(\eta) := 0.00115 - 1.7\eta = \frac{23}{20000} - \frac{17}{10}\eta\), so that \(r(\eta) \ge 3/10000\) throughout \(0 \le \eta \le 1/2000\) and \(r(0) = 23/20000\). On the closed XY rectangle \(R_{\mathrm{XY}} := [0, 1/2000] \times [0, 61/200]\):
\begin{enumerate}
  \item For every \((\eta, g) \in R_{\mathrm{XY}}\), every \(\omega \in \Gr(g,\eta)\) satisfies \(b_X(\omega) + b_Y(\omega) \ge 2 r(\eta)\), and every \(\omega \in \Per(g,\eta)\) satisfies \(b_X(\omega) = b_Y(\omega) \ge r(\eta)\).
  \item For every \(\varepsilon > 0\), there exists \(L_0(\varepsilon)\) such that for every \(L \ge L_0(\varepsilon)\) with \(m = L+3\) even, every \((\eta, g) \in R_{\mathrm{XY}}\), and every normalized ground eigenvector \(\psi\) of \(H_m(g,\eta)\), \(m_x^2(\psi) = m_y^2(\psi) \ge r(\eta) - \varepsilon\).
  \item At the XY line \(\eta = 0\), for every \(0 \le g \le 61/200\):
  \begin{itemize}
    \item every \(\omega \in \Gr(g,0)\) satisfies \(b_X(\omega) + b_Y(\omega) \ge 23/10000\);
    \item there exists \(\omega_0 \in \Gr(g,0)\) with \(b_X(\omega_0) = 0\) and \(b_Y(\omega_0) \ge 23/10000\);
    \item \(\Per(g,0)\) is nonempty and every \(\omega \in \Per(g,0)\) satisfies \(b_X(\omega) = b_Y(\omega) \ge 23/20000\).
  \end{itemize}
\end{enumerate}
\end{theorem}

\section{Discussion and Open Problems}\label{sec:discussion}

The results established here provide a unified rigorous picture of the weakly and moderately frustrated square-lattice spin-\(1/2\) \(J_1\)--\(J_2\) XXZ antiferromagnet across all exchange anisotropies \(\eta \ge 0\). Three physical and methodological aspects merit particular emphasis.

\paragraph{1. Frustrated reflection positivity without Marshall signs.}
For \(g > 0\), the Marshall rotation~\cite{Marshall1955} leaves positive off-diagonal matrix elements on diagonal bonds in the \(S^z\) basis, obstructing direct Perron--Frobenius uniqueness proofs and introducing a sign problem in conventional quantum Monte Carlo simulations~\cite{Sorella1998} (even though numerical studies suggest that the ground-state Marshall sign rule itself can persist under weak frustration~\cite{Richter1994}). In Theorems~\ref{thm:finite-gaussian} and~\ref{thm:finite-unique}, bond-bisecting plaquette reflection positivity bypasses this obstruction entirely across the full classical N\'eel window \(0 \le g < 1/2\): Gaussian domination holds for arbitrary complex wavefunctions, and full Schmidt rank across an axis cut guarantees phase-uniqueness on every even torus without any reality or sign hypothesis. Retaining the exact frustrated dispersion \(\varepsilon_g(p) = (1-2g)(1-\gamma(p)) + g(1-\cos p_1)(1-\cos p_2)\) is essential to push certified easy-plane N\'eel order to \(g = 61/200 = 0.305\) at the XY endpoint, more than \(60\%\) of the numerical N\'eel boundary \(g_c \approx 0.50\) reported by DMRG~\cite{Chan2023}.

\paragraph{2. Finite-size diagnostics of first-order anisotropy transitions.}
Theorems~\ref{thm:spectral-slopes} and~\ref{thm:scaling-limits} formalize the finite-size rounding of symmetry-switching first-order quantum transitions using a direct surface bound rather than a finite-size tunneling-gap estimate (cf.~\cite{Campostrini2014}). On any finite even torus with \(0 \le g < 1/2\), the unique ground state at \(\eta = 1\) is an \(SU(2)\) singlet, so the Hellmann--Feynman formula~\cite{Feynman1939} gives \(\partial_\eta e_m(g,1) = e_m(g,1)/3\), whose limit \(e(g,1)/3\) lies strictly between the two thermodynamic one-sided slopes throughout \(0 \le g \le c\). At any fixed \(0 \le g < 1/2\), probing \(\eta = 1 \pm d\) in the scaling window \(d \downarrow 0\), \(m d \to \infty\) suffices to suppress the finite-size seam error \(O(1/(md))\) and recover both thermodynamic slopes (which are strictly distinct on \(0 \le g \le c\)); when \(g_n \downarrow 0\) simultaneously, the finite-torus staggered spin triples jump cleanly between \((R/2, R/2, 0)\), \((R/3, R/3, R/3)\), and \((0, 0, R)\) (Figure~\ref{fig:scaling}(a)).

\paragraph{3. Comparison with numerical phase diagrams and open problems.}
Our certified easy-plane envelope \(U(\eta)\) drops from \(g = 0.305\) at \(\eta = 0\) to \(g = 0.002\) at \(\eta = 19/25 = 0.76\), while near and above isotropy (\(\eta \in [0.76, \infty)\)) the uniform frustration radius \(c \in (0, 1/4]\) remains existential. Several sharp mathematical problems remain open:
\begin{enumerate}
  \item \emph{Explicit frustration radius near isotropy.} While~\cite{Goel2026} reports an explicit isotropic even-torus bound for \(0 \le g \le 1/20000\), it remains open to establish a sizable explicit common radius \(c > 0\) certifying both the derivative jump and the order floors for all translation-invariant minimizers across \(\eta \ge 0\) in Theorem~\ref{thm:main-transition} (for example, by certifying cluster inequalities directly at \(g > 0\) near \(\eta = 1\)).
  \item \emph{Explicit easy-axis region for \(\eta > 1\).} Outside the asymptotic strong-axis regime \(128(1+g) \le (1-2g)\eta\) of Theorem~\ref{thm:bragg-stability}(2) and the existential strip \(0 \le g \le c\), certifying a quantitative two-parameter easy-axis N\'eel region for intermediate \(\eta > 1\) is open.
  \item \emph{Complementary Bragg vanishing at fixed \(g > 0\).} Determining whether \(b_Z(\omega) = 0\) on the easy plane (\(\eta < 1\)) and \(b_X(\omega) + b_Y(\omega) = 0\) on the easy axis (\(\eta > 1\)) hold for all \(\omega \in \Gr(g,\eta)\) at fixed positive \(g > 0\) (and not merely in the joint limit \(g \downarrow 0\) of Theorem~\ref{thm:aligned-selection}(3)) remains open, as does determining the full extremal structure of \(\Gr(g,1)\) at \(g > 0\).
  \item \emph{Sharper derivative jump and intermediate non-magnetic phase.} Even after the rotated-window improvement from \(2^{-15145}\) to \(2^{-3831}\), the explicit jump lower bound leaves vast room for quantitative tightening; a direct variational-bootstrap bound on \(\beta_{\mathrm{nn}}\) could improve the lower bound by orders of magnitude. At larger frustration near \(g \approx 1/2\), rigorously proving the destruction of N\'eel order and the emergence of a valence-bond or spin-liquid phase remains a major open challenge in view of the competing numerical scenarios~\cite{Gong2014,Wang2018,Nomura2021,Qian2024}.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All 51 canonical theorems and all enhanced targets described in this paper have been formally proved in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 repository \code{frustrated-xxz-lean} (revision \code{bdda72d}, publicly available at \url{https://github.com/takkyu2/frustrated-xxz-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25614149}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point arithmetic or external solver verdict is trusted during kernel verification: Python scripts emit candidate integer tables as pure Lean files checked directly inside the Lean kernel.

\subsection{Repository structure and declaration concordance}\label{subsec:concordance}

Because the largest assembled closures exceed standard Git hosting limits (the full 51-theorem build scope spans 20,119 Lean modules and 2.59~GB uncompressed, with 20,117 \code{Solution} modules and a declaration-traced transitive proof closure of 19,349 modules totaling 2,584,479,400 source bytes), the standalone repository stores the compact handwritten sources, seed tables, certificate generators, and 15 SHA-256 witness manifests (1,303 tracked files totaling 10,070,956 bytes, or 9.60~MiB, including 1,205 Lean source files: 428 under \code{J1J2/}, 734 under \code{XXZ/}, 35 under \code{XY/}, plus 8 root and script Lean files) and assembles self-contained standalone Lake projects on demand via \code{scripts/assemble.py}. The canonical specification \code{Challenge.lean} (588 physical lines, 31,295 bytes) imports only \code{Mathlib}, states all 60 model definitions in the \code{J1J2} namespace, and places one \code{sorry} placeholder at each of the 51 comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (675 physical lines, 37,067 bytes) imports no part of \code{Challenge.lean}, repeats the model definitions verbatim, and supplies complete proofs with zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, and zero \code{native_decide}. Upstream unfrustrated \code{XXZ/} and \code{XY/} modules (and, for the large \code{plane}, \code{transition --sharp}, and \code{complete} assemblies, verified cluster certificates from \code{square_xxz_generated_d09fa2c7a.tar.zst}) are drawn from the companion formalization \code{square-xxz-lean}~\cite{SquareXXZLean}.

Tables~\ref{tab:concordance-a} and~\ref{tab:concordance-b} map all 51 canonical declarations in \code{Challenge.lean} / \code{Solution.lean} (in the exact order of \code{comparator.json}) together with the additional declarations of the specialized \code{transition --sharp}, \code{ribbon}, and \code{spin} assemblies to the numbered results in this paper.

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~I: canonical targets 1--30 in \code{Challenge.lean} / \code{Solution.lean}, namespace \code{J1J2}, in exact \code{comparator.json} order).}
\label{tab:concordance-a}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{J1J2.*}) & Paper result & Summary \\
\midrule
1 & \code{finite_gaussian} & Thm.~\ref{thm:finite-gaussian} & Simultaneous Gaussian domination (\(0 \le g \le 1/2\)) \\
2 & \code{box_limit} & Thm.~\ref{thm:infrared}(1) & Convergence \(e_{L+3}^{\mathrm{gauge}}(g,\eta) \to e(g,\eta)\) \\
3 & \code{bragg_stability} & Thm.~\ref{thm:bragg-stability}(1) & Continuity of \(b_X+b_Y\) and \(b_Z\) (\(g < 1/2\)) \\
4 & \code{zero_x} & Prop.~\ref{prop:zero-x} & Minimizer with \(b_X = 0\) at every coupling \\
5 & \code{strong_axis} & Thm.~\ref{thm:bragg-stability}(2) & \(b_Z \ge 1/16\) for \(128(1+g) \le (1-2g)\eta\) \\
6 & \code{envelope} & Thm.~\ref{thm:slope-criterion}(1) & Attainment of \(\partial_\eta^\pm e(g,\eta)\) via \(B_z\) \\
7 & \code{endpoints} & Thm.~\ref{thm:transition-persistence}(1) & Outer order on \(\eta \le 89/200\) and \(\eta \ge 133/100\) \\
8 & \code{cusp_transfer} & Thm.~\ref{thm:transition-persistence}(2) & Qualitative cusp transfer from \(R > 0\) \\
9 & \code{local_transfer} & Thm.~\ref{thm:transition-persistence}(2) & Local order \& cusp transfer from \(R \ge 81/10000\) \\
10 & \code{finite_unique} & Thm.~\ref{thm:finite-unique} & Phase-uniqueness on even tori (\(g < 1/2\)), via full Schmidt rank \\
11--12 & \code{periodic_exists}, \code{periodic_ground} & Prop.~\ref{prop:periodic} & Existence of \(\Per\), \(\Per \subseteq \Gr\), \(b_X = b_Y\) \\
13 & \code{periodic_outer} & Thm.~\ref{thm:transition-persistence}(1) & Periodic outer bound \(b_X = b_Y \ge 1/2000\) \\
14--15 & \code{easy_plane}, \code{periodic_easy_plane} & Thm.~\ref{thm:region-order}(2) & 12-site easy-plane subregion (\(0 \le \eta \le 0.63\)) \\
16 & \code{magnetization_limit} & Thm.~\ref{thm:mag-limit} & Finite-torus \(m_\alpha^2 \to b_\alpha\) along varying couplings \\
17 & \code{uniform_boxes} & Thm.~\ref{thm:region-order}(3) & Uniform finite-torus threshold on \(0 \le \eta \le 0.63\) \\
18 & \code{strip_bound} & Prop.~\ref{prop:strip-bound} & Four width-4 strip certified energy upper bounds \\
19--21 & \code{xy_order}, \code{periodic_xy_order}, \code{uniform_xy_boxes} & Sec.~\ref{subsec:xy-ribbon} & Canonical XY rectangle (\(1/5000\); strengthened by \code{ribbon}) \\
22--24 & \code{continuous_region}, \code{knots}, \code{inclusion} & Thm.~\ref{thm:region-order}(1) & Continuity, concavity of \(U\), 10 knots, \(G \le U\) \\
25--27 & \code{region_order}, \code{periodic_region}, \code{full_G} & Thm.~\ref{thm:region-order}(2) & Easy-plane N\'eel order on \(0 \le g \le U(\eta)\) and \(G(\eta)\) \\
28--29 & \code{uniform_region}, \code{torus_liminf} & Thm.~\ref{thm:region-order}(3) & Uniform finite-box threshold and \(\liminf \ge 1/5000\) \\
30 & \code{xy_tip} & Sec.~\ref{subsec:xy-ribbon} & Canonical tip \((0, 61/200)\): \(23/10000\), \(23/20000\) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~II: canonical targets 31--51 in \code{Challenge.lean} / \code{Solution.lean} and additional targets in the specialized \code{transition --sharp}, \code{ribbon}, and \code{spin} assemblies).}
\label{tab:concordance-b}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{J1J2.*}) & Paper result & Summary \\
\midrule
31 & \code{isotropic_floor} & Prop.~\ref{prop:reference-point} & Unconditional \(b_X + b_Y + b_Z \ge 81/10000\) at \((0,1)\) \\
32--33 & \code{anisotropy_jump}, \code{transition} & Thm.~\ref{thm:transition-persistence}(3) & Unconditional local cusp and order floors \\
34--36 & \code{aligned_gap}, \code{rate_limits}, \code{selection} & Thm.~\ref{thm:aligned-selection} & Orthogonal witnesses, right continuity, joint selection \\
37 & \code{smooth_boxes} & Thm.~\ref{thm:spectral-slopes} & Differentiability of \(e_m^{\mathrm{gauge}}\) at \(\eta = 1\) \\
38 & \code{slope_separation} & Thm.~\ref{thm:explicit-jump} & Center gaps \(\ge \Jump(0)/6\); opposite secant and bond-rate gaps \(\ge \Jump(0)/2\) \\
39 & \code{uniform_transition} & Thm.~\ref{thm:transition-persistence}(3) & Single \(c > 0\) covering all \(\eta \ge 0\) \\
40--41 & \code{explicit_jump}, \code{quantitative_transition} & Thm.~\ref{thm:explicit-jump} & Explicit \(2^{-15144}\) / \(2^{-15145}\) jump and all-\(\eta\) order \\
42--44 & \code{matrix_energy}, \code{ground_spectrum}, \code{spectral_limit} & Prop.~\ref{prop:matrix-spectrum} & Hermitian matrix \(H_m\), least eigenvalue, limit \(e(g,\eta)\) \\
45 & \code{spectral_slopes} & Thm.~\ref{thm:spectral-slopes} & Differentiability of \(e_m(g,\cdot)\) at \(\eta = 1\) \\
46 & \code{slope_criterion} & Thm.~\ref{thm:slope-criterion}(2) & Exact jump max, differentiability iff \(B_z = e/3\), thirds \\
47 & \code{surface_error} & Prop.~\ref{prop:surface-error} & Seam error \((1+\abs{\eta})(4+8\abs{g})/m\) \\
48 & \code{resolved_gap} & Thm.~\ref{thm:resolved-gap} & Finite secant and \(B_z^{(m)}\) resolution inequality \\
49--51 & \code{scaling_witness}, \code{slope_limits}, \code{three_limits} & Thm.~\ref{thm:scaling-limits} & Nonvacuity, slope limits, and staggered spin triples \\
\midrule
Sharp & \code{explicit_jump}, \code{quantitative_transition}, \code{finite_resolution} & Thms.~\ref{thm:explicit-jump}, \ref{thm:resolved-gap} & \code{transition --sharp} (29 targets): \(2^{-3830}\) / \(2^{-3831}\) jump and \(2^{-3831} m d \ge 96 \Rightarrow \ge 2^{-3832}\) \\
Ribbon & \code{transverse_order}, \code{transverse_periodic}, \code{transverse_boxes}, \code{xy_interval} & Thm.~\ref{thm:xy-ribbon} & \code{ribbon} (15 targets): \(r(\eta) = 0.00115 - 1.7\eta\) across XY rectangle and \(23/20000\) across \(0 \le g \le 61/200\) \\
Spin & \code{quantitative_transfer} & Thms.~\ref{thm:explicit-jump}, \ref{thm:scaling-limits} & \code{spin} (23 targets): conditional \(81/10000 \Rightarrow\) explicit jump and nondifferentiability; scaling core with \(R \ge 0\) (dual-kernel verified) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Section-by-section Lean module mapping}\label{subsec:module-map}

To keep the mathematical exposition in Sections~\ref{sec:model}--\ref{sec:easyplane} free of implementation identifiers, Table~\ref{tab:module-map} collects the complete correspondence between the definitions, proof stages, and certificate constructions in the main text and the underlying Lean modules, internal declarations, and certificate generator scripts in \code{frustrated-xxz-lean}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section mapping between main-text definitions and proof stages (Sections~\ref{sec:model}--\ref{sec:easyplane}) and the corresponding Lean modules, internal declarations, and certificate scripts in \code{frustrated-xxz-lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules, declarations, and scripts \\
\midrule
\S\ref{sec:model} & Finite tori, spins, energies, states, Bragg weights & \code{Challenge.lean} (\code{step}, \code{diagStep}, \code{Site}, \code{Config}, \code{Wave}, \code{mass}, \code{ev}, \code{ladder}, \code{hamiltonian}, \code{torusEnergy}, \code{energy}, \code{TorusGround}, \code{boxMin}, \code{densityL}, \code{Word}, \code{pureMoments}, \code{TI}, \code{physical}, \code{Ground}, \code{zRate}, \code{Periodic}, \code{bragg}, \code{staggeredSq}); \code{J1J2/Atoms.lean}, \code{J1J2/Physical.lean} \\
\S\ref{subsec:gaussian} & Plaquette RP, Gaussian domination, full dispersion & \code{J1J2/Plaquette.lean}, \code{J1J2/Boundary.lean}, \code{XXZ/CompletionC.lean}, \code{J1J2/Dominate.lean} (\code{penalty}, \code{with_extra}), \code{XXZ/ReflectTotal.lean}, \code{J1J2/FullFee.lean} (\code{Sharp.gaussian}) \\
\S\ref{subsec:infrared} & Energy limit, real-space IR, Bragg stability, \(b_X=0\) & \code{J1J2/SurfacePrice.lean}, \code{J1J2/Infrared.lean}, \code{J1J2/Atoms.lean} (\code{Bound.square}, \code{Bound.root}), \code{J1J2/Bragg.lean}, \code{J1J2/ZeroX.lean} \\
\S\ref{subsec:uniqueness} & Full Schmidt rank, uniqueness, torus convergence & \code{J1J2/Schmidt.lean} (\code{line he false 0}), \code{J1J2/HalfSupport.lean}, \code{J1J2/Fold.lean}, \code{J1J2/Column.lean}, \code{J1J2/TorusWindow.lean} (\code{Control.upper}), \code{J1J2/TorusLimit.lean} \\
\S\ref{subsec:envelope}--\ref{subsec:transfer} & Variational slopes, calibration, uniform transfer, selection & \code{J1J2/Slopes.lean}, \code{J1J2/Sweep.lean}, \code{J1J2/SpinSweep.lean}, \code{J1J2/ReferencePoint.lean} (\code{Top}), \code{J1J2/Align.lean}, \code{J1J2/OrbitSum.lean}, \code{J1J2/CuspBonus.lean}, \code{J1J2/CuspGap.lean}, \code{J1J2/Uniform.lean}, \code{J1J2/Stability.lean}, \code{J1J2/Endpoints.lean}, \code{XXZ/RebateOrder.lean} (\code{Rebate.small}, \code{Rebate.large}), \code{J1J2/Selection.lean}, \code{J1J2/RelativeGap.lean} \\
\S\ref{subsec:explicit-jump} & Charge-two propagation (\(Q_{186}\) and rotated \(\widetilde Q_{54}\)) & \code{J1J2/CuspSignal.lean} (\code{PureField}), \code{J1J2/CuspLinear.lean}, \code{J1J2/CuspAverage.lean} (\code{Square.square 183}), \code{J1J2/CuspEffective.lean}; rotated refinement: \code{J1J2/SharpEnergy.lean}, \code{J1J2/SharpTop.lean}, \code{J1J2/DyadicShift.lean}, \code{J1J2/SlantAverage.lean} (\code{tile (Square.square 51)}), \code{J1J2/SlantBudget.lean}, \code{J1J2/SlantConclusion.lean} \\
\S\ref{sec:scaling} & Spin matrix, smooth derivative, surface error, scaling & \code{J1J2/SpinHamiltonian.lean}, \code{J1J2/SpinSweep.lean}, \code{J1J2/SurfacePrice.lean}, \code{J1J2/SurfaceSecants.lean}, \code{J1J2/SurfaceView.lean}, \code{J1J2/SurfaceTriplet.lean} \\
\S\ref{subsec:momentum-ir} & Twirl, neutral projection, discrete IR filter & \code{J1J2/Twirl.lean}, \code{J1J2/MosaicNeutral.lean}, \code{J1J2/Correlations.lean}, \code{J1J2/Tangent.lean}, \code{J1J2/Epoch.lean}, \code{J1J2/Binomial.lean}, \code{J1J2/FeeLimit.lean} (\code{Pays.order}) \\
\S\ref{subsec:certificates}--\ref{subsec:region-U} & Width-4 strips, 12-/13-site Gram bounds, \(G \le U\) & \code{scripts/seam.py} (\code{XY}/\code{Low}/\code{Half}/\code{High}), \code{J1J2/SeamChecked.lean}, \code{J1J2/SeamPressure.lean}; \code{J1J2/FoldPositive.lean}, \code{J1J2/FoldGram.lean}, \code{J1J2/FoldCheck.lean}; 12-site cross: \code{scripts/crown.py} (204 files), \code{J1J2/CrownPrice.lean}, \code{J1J2/TorusCompact.lean}; 13-site \(\ell^1\) ball: \code{scripts/diamond.py}, \code{scripts/mosaic.py}, \code{J1J2/StencilBound.lean}, \code{J1J2/BlendPrice.lean}, \code{J1J2/BlendDeck.lean} (\code{side0}--\code{side9}), \code{J1J2/BlendPatch.lean}, \code{J1J2/BlendRegion.lean}, \code{J1J2/BlendCurve.lean} (\code{G}, \code{U}), \code{J1J2/BlendOrder.lean} \\
\S\ref{subsec:xy-ribbon} & Embedded 9-site support and XY rectangle (\code{ribbon}) & \code{scripts/wing.py}, \code{J1J2/WingProof.lean}, \code{J1J2/RibbonSupport.lean} (\code{floorXY}, \code{credit}, \code{drift}), \code{J1J2/RibbonJoin.lean}, \code{J1J2/RibbonOrder.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Archived verification record and scope}\label{subsec:verif-record}

As documented in \code{docs/Verification.md} of \code{frustrated-xxz-lean}, all six standalone assemblies were verified on x86-64 Linux using Lean~4.36.0 and Mathlib~v4.36.0. For every assembly, \code{scripts/surface.py} checks toolchain pins, \code{module} headers, per-file line limits, and metadata alignment; \code{scripts/Interface.lean} loads \code{Challenge} and \code{Solution} into separate environments forked from the same Mathlib input, verifies body-for-body equality of every named model definition and exact type equality of every public theorem via \code{Lake.Check.compareAt}, and audits every local logical declaration in \code{Solution} via \code{Lake.Check.Axioms}, confirming exclusive dependence on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}; and \code{scripts/Trace.lean} records the transitive local dependency closure. For the compact \code{spin}, \code{ribbon}, and \code{public} assemblies, both Lean's default kernel and the independent external checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--jobs=2 --verified}) independently replayed and accepted identical exported \code{Solution} payloads inside \code{bubblewrap} sandboxes. Table~\ref{tab:assemblies} summarizes the archived measurements across all six assemblies.

\begin{table}[htbp]
\centering\footnotesize
\caption{Archived verification measurements across all six standalone assemblies generated from \code{frustrated-xxz-lean} (Lean~4.36.0 / Mathlib~v4.36.0 on x86-64 Linux; theorem counts overlap across assemblies and are not additive).}
\label{tab:assemblies}
\begin{tabularx}{\linewidth}{@{}lrrrr>{\raggedright\arraybackslash}X@{}}
\toprule
Assembly & Targets / defs & Solution mods & Checkout bytes & Logical decls & Kernel verification outcome \\
\midrule
\code{complete} & 51 / 60 & 20,117 & 2,592,213,254 & 358,457 & Standard Lean~4.36.0 (385,530 CPU~s; peak RSS 46.50~GiB) + \code{Interface} + \code{Trace} \\
\code{transition --sharp} & 29 / 58 & 18,867 & 2,192,702,583 & 319,443 & Standard Lean~4.36.0 (309,367 CPU~s; peak RSS 46.50~GiB) + \code{Interface} + \code{Trace} \\
\code{plane} & 30 / 50 & 2,080 & 406,562,322 & 54,682 & Standard Lean~4.36.0 independent Lake build + \code{Interface} \\
\code{public} & 21 / 48 & 1,315 & 66,053,765 & 27,677 & Lake + \code{Interface} + dual-kernel \code{lake comparator} (Lean + \code{con-ron} 92,090 decls, 20,598~s) \\
\code{spin} & 23 / 58 & 752 & 3,511,022 & 13,493 & Clean Lake (1,337~s) + dual-kernel replay (Lean 198~s, \code{con-ron} 26~s / 74,867 decls) \\
\code{ribbon} & 15 / 54 & 964 & 13,936,138 & 19,266 & Clean Lake (2,621~s) + dual-kernel replay (Lean 3,811~s, \code{con-ron} 1,261~s / 60,319 decls) \\
\bottomrule
\end{tabularx}
\end{table}

\par\smallskip\noindent\emph{Scope of verification.}\enspace
Because the \code{complete} (2.59~GB) and \code{transition --sharp} (2.19~GB) checkouts exceed the 500~MiB Palomar Registry checkout limit, and even a reduced isotropic-only export produces a 1.15~GB \code{Solution.jsonl} that exceeds a 32~GiB RAM cgroup under both \code{con-ron} and single-process Lean export replay, the full 51-theorem and 29-theorem sharp assemblies claim standard Lean~4.36.0 kernel verification only; independent \code{con-ron} verification applies strictly to the \code{ribbon}, \code{spin}, and \code{public} assemblies listed in Table~\ref{tab:assemblies}. The archived runs in Table~\ref{tab:assemblies} were recorded prior to final comment-only docstring polishing across \code{Challenge.lean}, \code{Solution.lean}, and 84 handwritten \code{J1J2/} modules (verified mechanically to leave 100\% of comment-stripped Lean code tokens, imports, proof terms, toolchain pins, seed tables, and all 15 witness manifests unchanged). No external registry review or third-party audit is claimed, and the English prose in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}